\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[nopatch=item]{microtype}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tom C. van der Zanden},
 pdftitle={Approximating and computing the treewidth of planar graphs},
 pdfkeywords={planar graphs, treewidth, approximation schemes, exact algorithms, brambles}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\pntw}{\textnormal{\textsc{Planar Treewidth}}}
\newcommand{\tw}{\operatorname{tw}}

\newcommand{\co}[1]{\overline{#1}}
\newcommand{\pr}[1]{\widehat{#1}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\bigsd}{\mathop{\bigtriangleup}}
\newcommand{\eps}{\varepsilon}
\newcommand{\FF}{\mathbb F}
\newcommand{\len}[1]{\lVert #1\rVert}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cM}{\mathcal M}
\setlist{leftmargin=1.7em,topsep=3pt,itemsep=2pt,parsep=0pt}
\definecolor{ink}{HTML}{183348}
\definecolor{pine}{HTML}{00685D}
\definecolor{sea}{HTML}{21608A}
\definecolor{rust}{HTML}{AA4827}
\definecolor{note}{HTML}{425D70}
\definecolor{linecol}{HTML}{7D94A3}
\definecolor{warm}{HTML}{F9DED0}
\definecolor{cool}{HTML}{DDECF6}
\definecolor{mint}{HTML}{DBF1E9}
\definecolor{slate}{HTML}{667F92}
\definecolor{pale}{HTML}{EEF2F4}
\tikzset{every picture/.style={line cap=round,line join=round,>=stealth,font=\small},
 inkline/.style={draw=ink,line width=.9pt},
 common/.style={draw=pine,line width=1.6pt},
 aline/.style={draw=rust,line width=1.25pt},
 bline/.style={draw=sea,line width=1.25pt},
 ghost/.style={draw=linecol,thin,dashed}}
\newcommand{\pointat}[1]{\fill[ink] (#1) circle (1.7pt);}

\newcommand{\radnode}[2]{\fill[ink] (#1,#2) circle (1.7pt);}
\newcommand{\facenode}[2]{\draw[ink,fill=white,line width=.6pt] (#1,#2) ++(-1.6pt,-1.6pt) rectangle ++(3.2pt,3.2pt);}
\title{A polynomial-time approximation scheme and a $2^{O(n^{1/4}\log n)}$-time algorithm for treewidth on planar graphs}
\author{Tom C. van der Zanden\\[4pt]
\small Department of Data Analytics and Digitalisation, School of Business and Economics,\\
\small Maastricht University, Maastricht, The Netherlands}
\date{12 December 2026 \quad Revised 17 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We give two algorithms for finding tree decompositions of planar graphs.
Let $G$ be a planar graph with $n$ vertices and treewidth $t$. For each
fixed $\eps$, $0<\eps\le 1$, we give an $n^{O(1/\eps)}$ time algorithm
that finds a tree decomposition of $G$ of width at most $(1+\eps)t$, i.e., a polynomial-time approximation scheme (PTAS).
Secondly, we give an exact algorithm that finds a tree decomposition of $G$ of
minimum width in $n^{O(\sqrt t)}$ time, for $t\ge 1$. As the treewidth
of a planar graph is $O(\sqrt n)$, the latter algorithm uses
$2^{O(n^{1/4}\log n)}$ time. Both algorithms are deterministic.

For triconnected plane graphs we characterise treewidth in terms of
trees with the edges of the graph as leaves.
We obtain such a tree directly from a tree decomposition. We also give a self-reduction for treewidth on planar graphs, so the exact algorithm can be made constructive.

Both algorithms describe each class of such a partition by a closed curve in the radial graph, cut at checkpoints joined by fixed shortest radial paths. Replacing a piece of a curve by a shortest path can move many edges to the other side. The approximation scheme changes a description one checkpoint at a time, each change being one filling of a short triangle, and combines overlapping derivations so that the loss in width does not depend on the depth of the recursion. The exact algorithm solves a system of linear equations over $\FF_2$ whose variables are the sides of sets with short descriptions. A bramble of order larger than $K$ gives a solution. A tree decomposition of small width gives a contradiction, provided that different descriptions of the same tight separator can be identified; this is done by certifying one accessible completion of a layout.

This paper simplifies the proofs of an earlier version and improves
the time bound for the exact algorithm from $2^{O(n^{1/4}(\log n)^{3/2})}$
to $2^{O(n^{1/4}\log n)}$.
\end{abstract}

\begingroup\small
\paragraph{AI use.}
The first version~\cite{vone} was developed by the contributor in exchanges
with ChatGPT~6.3, starting from~\cite{vdz}, which also used substantial
AI assistance (ChatGPT~6.2 and 6.3 and Claude Fable~5.1/5.2/Opus 5.5). ChatGPT~6.3 subsequently revised the proofs and
improved the running time. The contributor has studied the earlier $2^{O(\sqrt n\log\log n)}$-time algorithm \cite{vdzone} in detail, but has not yet studied these new results. The contributor has partially understood the PTAS result.
\par\endgroup

\clearpage
\tableofcontents

\section{Introduction}\label{sec:intro}

Computing treewidth is NP-hard on general graphs~\cite{acp}, and it remains NP-hard on cubic graphs~\cite{cubic}. For planar graphs the complexity of the problem is a long-standing open question~\cite{cubic,gktz}: neither a polynomial-time algorithm nor a proof of NP-hardness is known. We consider the following decision problem.

\begin{quote}
\noindent\pntw\\[2pt]
\textit{Instance.}\quad A planar graph $G=(V,E)$ and a nonnegative integer $k$.\\
\textit{Question.}\quad Is the treewidth of $G$ at most $k$?
\end{quote}

\subsection{Results}

We write $\tw(G)$ for the treewidth of $G$ and $n$ for $|V|$.
Our first result is a polynomial-time approximation scheme (PTAS).

\begin{theorem}\label{thm:ptas}
For each fixed $\eps$, $0<\eps\le 1$, there is an $n^{O(1/\eps)}$ time
algorithm that, given a planar graph $G$, finds a tree decomposition of
$G$ of width at most $(1+\eps)\tw(G)$.
\end{theorem}

For our second result it is convenient to use $K=k+1$. That is, $K$
is the maximum number of vertices we allow in a bag.

\begin{theorem}\label{thm:exact}
There is an algorithm that, given a planar graph $G$ and a positive
integer $K$, decides in $n^{O(\sqrt K)}$ time whether $\tw(G)<K$.
There is an algorithm that computes $t=\tw(G)$ and finds a tree
decomposition of $G$ of width $t$ in $n^{O(\sqrt t)}$ time for $t\ge 1$,
and in $2^{O(n^{1/4}\log n)}$ time in general.
\end{theorem}

The algorithm behind Theorem~\ref{thm:ptas} is constructive. To make Theorem~\ref{thm:exact} constructive, we give a self-reduction procedure in Section~\ref{sec:construct} (the usual self-reduction of eliminating a vertex does not preserve planarity).

\subsection{Earlier work}

A closely related graph parameter is branchwidth. The branchwidth
of a planar graph can be computed in polynomial time, by the ratcatcher
algorithm of Seymour and Thomas~\cite{ratcatcher} or the algorithm of Gu
and Tamaki~\cite{gutamaki}. For graphs with at least two edges we have,
by a result of Robertson and Seymour~\cite{gm10},
\[
  \operatorname{bw}(G)\le \tw(G)+1
  \le \max\{2,\lfloor 3\operatorname{bw}(G)/2\rfloor\}.
\]
The transformation of a branch decomposition to a tree decomposition
thus gives, for a planar graph, a tree decomposition of width at most
$3\tw(G)/2+1/2$. By solving the problem exactly for small values of
the treewidth~\cite{acp}, we obtain, for each fixed $\delta>0$, a
polynomial time $(3/2+\delta)$-approximation algorithm. Kammer and
Tholey~\cite{kt} give a linear time algorithm with a constant performance
ratio for planar graphs.

For general graphs, Feige, Hajiaghayi and Lee~\cite{fhl} give a polynomial
time approximation algorithm with performance ratio $O(\sqrt{\log t})$.
A tree decomposition of width at most $2t+1$ can be found in
$2^{O(t)}n$ time~\cite{korhonen}, and one of minimum width in
$2^{O(t^2)}n^{O(1)}$ time~\cite{kl}. Bonnet~\cite{bonnet} showed that it
is NP-hard to approximate treewidth within a factor of $1.00005$.
Therefore, treewidth does not admit a PTAS on general graphs (unless $\mathrm P=\mathrm{NP}$).

As planar graphs have treewidth $O(\sqrt n)$~\cite{ft}, one obtains an
$n^{O(\sqrt n)}$ time algorithm for \pntw\ by using the algorithm of
Arnborg, Corneil and Proskurowski~\cite{acp}, or algorithms using
potential maximal cliques~\cite{bt,fktv}. For results on minimal
separators and potential maximal cliques of planar graphs, see
\cite{bmt,mazoit,ftvplanar,gktz}. Bouchitt\'e, Mazoit and
Todinca~\cite{bmt} relate the minimal separators of a plane graph to
cycles in its vertex--face incidence graph, that is, the radial graph,
and describe the maximal cliques of minimal triangulations of
triconnected plane graphs by regions bounded by a cycle, or by a cycle
together with a path that meets it only at its ends. Fomin, Todinca
and Villanger~\cite{ftvplanar} characterise the potential maximal cliques
of planar graphs by $\theta$-structures: three curves with common ends,
each two of which form a noose. Grigoriev et al.~\cite{gktz}
give a characterisation and a polynomial delay enumeration algorithm
for the potential maximal cliques of triconnected planar graphs.
Earlier bounds obtained by the contributor are
$2^{O(\sqrt n\log\log n)}$~\cite{vdzone} and
$2^{O(\sqrt n)}$~\cite{vdz}. The first version of this
paper~\cite{vone} gives the approximation scheme and an
$n^{O(\sqrt{K\log(2K)})}$ time algorithm for the decision problem; this paper simplifies the proofs and improves the presentation thereof, and the running time of the exact algorithm is improved.

\subsection{Outline of the algorithms}

Consider a node of degree three of a branch decomposition. Deleting the
node partitions the edges of $G$ into three sets. Suppose, for the
moment, that at most $K$ vertices are incident with edges in at least
two of the three sets. If this holds for each such node, we have a tree
decomposition with bags of size at most $K$. Bounding the order of
each of the three cuts separately by $K$ would give only a bound of
$\lfloor 3K/2\rfloor$ on the bag size.

We show that, if $\tw(G)<K$, we can always obtain a tree with the first
property. Moreover, after a standard reduction, we can require that each
of the three sets is bounded by a simple closed curve, formed by two of
three paths with the same end points in the radial graph. The proof
uses only a tree decomposition and an embedding of $G$. Trees with
the edges as leaves and bags formed in this way are the partitioning
trees of Mazoit~\cite{mazoitsurface}; see also~\cite{amnt}. For
branchwidth, the analogous statement is that a plane graph has an
optimal branch decomposition in which every middle set is given by a
noose, a sphere cut decomposition~\cite{ratcatcher,gutamaki,dpbf}.
There each of the three cuts at a node is bounded separately, while
here the bound is on the union of the three paths, which form
essentially a $\theta$-structure in the sense of~\cite{ftvplanar}.
For planar triangulations, Merker, Schneider and Ueckerdt~\cite{msu}
show that an optimal tree decomposition can be chosen such that every
adhesion set induces a cycle.

How many of these curves do we have to consider? A curve has at most
$2K$ edges. If we specify a vertex of the curve at intervals of $d$
edges and join successive specified vertices by fixed shortest paths,
we need only $n^{O(1+K/d)}$ possibilities. For other uses of shortest
paths in planar graph algorithms see e.g.~\cite{thorup,mp}. As
in~\cite{vdz}, a difficulty is that we may have moved many edges of
$G$ from one side of the curve to the other. We make use of the fact
that an alteration of a path common to two curves has the same effect
on both sets of edges.

For the approximation algorithm we take $d$ of order $\eps K$.
We can afford to change the division of a curve one point at a time.
We show that the extra vertices needed for doing this need to be counted
only once, irrespective of the depth of the recursion.

For the exact algorithm we use a system of linear equations over $\FF_2$.
The answer to the decision problem is yes if and only if the system has
no solution. A bramble of order larger than $K$ gives a solution.
The system resembles the slopes of Robertson and
Seymour~\cite{gm11}, which Seymour and Thomas~\cite{ratcatcher} use in
their min-max theorem for the branchwidth of plane graphs. A slope
chooses an inside for each short cycle of the radial graph, subject to
an axiom for theta graphs: the insides of the three cycles of a theta
graph do not cover the sphere. Here a value in $\FF_2$ is chosen for
each side of a short closed walk, and the condition at a fork of a tree
of disks plays the role of the theta axiom (Lemma~\ref{lem:full}).
To show the converse it is sufficient to obtain, from a solution, one
value for each side of each cut of the tree described above. The
difficulty occurs at the cuts of order close to $K$. These cuts occur
on disjoint paths in the tree. We use this property both to justify
additional equations and to show that sufficiently many of these
equations are obtained.

The time needed for the local computations is $n^{O(d)}$. Thus, to obtain
the bound of Theorem~\ref{thm:exact}, we would like to take
$d=\Theta(\sqrt K)$ and use $O(d)$ specified points per curve. For this
purpose it is important that in changing a curve we only have to count
the vertices added to its boundary. Also, we bound the number of extra
points needed on a curve by counting repeated distance values on a
collection of intervals of bounded overlap.

In Section~\ref{sec:prelim} we give some definitions and preliminary
results. In Section~\ref{sec:disks} we give the characterisation used by
both algorithms. The approximation algorithm is given in
Section~\ref{sec:approx}. Sections~\ref{sec:equations}--\ref{sec:system}
deal with the exact algorithm.

\section{Definitions and preliminary results}\label{sec:prelim}

We consider finite, simple, undirected graphs. We use $G=(V,E)$ to
denote the input graph. For a set $W\subseteq V$, $N_G(W)$ is the set of
vertices outside $W$ with a neighbour in $W$. We write $G[W]$ for the
subgraph induced by $W$, and $G-W$ for $G[V\setminus W]$. We use the
same notation for a connected component and its set of vertices.

\begin{definition}
A \emph{tree decomposition} of $G$ is a pair $(\mathcal X,T)$, with
$T=(I,F)$ a tree, and $\mathcal X=(X_i)_{i\in I}$ a family of subsets
of $V$, such that the following hold.
\begin{enumerate}
\item $\bigcup_{i\in I}X_i=V$.
\item For each $vw\in E$ there is an $i\in I$ with $v,w\in X_i$.
\item If $j$ is on the path from $i$ to $i'$ in $T$, then
$X_i\cap X_{i'}\subseteq X_j$.
\end{enumerate}
The sets $X_i$ are called \emph{bags}. The width of $(\mathcal X,T)$
is $\max_{i\in I}|X_i|-1$. The \emph{treewidth} of $G$, denoted by
$\tw(G)$, is the minimum width of a tree decomposition of $G$.
\end{definition}

For the graph without vertices we use a single empty bag and take
the treewidth to be zero. We use the following observations repeatedly.

\begin{observation}\label{obs:subtree}
Let $(\mathcal X,T)$ be a tree decomposition of $G$.
\begin{enumerate}
\item If $G[W]$ is connected, the nodes $i$ with $X_i\cap W\ne\varnothing$
induce a subtree of $T$.
\item If $W$ is a clique, then $W\subseteq X_i$ for some $i\in I$.
\end{enumerate}
\end{observation}
\begin{proof}
For each vertex the assertion in part 1 follows from the definition.
The subtrees belonging to adjacent vertices intersect. This gives
part 1 by taking unions, and part 2 by the Helly property of subtrees
of a tree (see e.g.~\cite{gavril}).
\end{proof}

\subsection{From the decision problem to the construction problem}\label{sec:construct}

Suppose we have an algorithm for {\pntw} (the decision ersion). We first show how to make this algorithm constructive: use it to find a tree decomposition of width at most $k$, if one
exists.

The operation of \emph{eliminating} a vertex $v$ consists of adding all
missing edges between neighbours of $v$ and deleting $v$. For instance,
eliminating any vertex of the octahedral graph gives a $K_5$. Thus we
cannot in general apply our algorithm to the resulting graph.

For $S\subseteq V$, let $H_S$ be obtained from $G-S$ by making $N_G(C)$
a clique for each component $C$ of $G[S]$. Note that $H_\varnothing=G$.

\begin{observation}\label{obs:torso}
For $v\in V\setminus S$, elimination of $v$ in $H_S$ gives
$H_{S\cup\{v\}}$. The component of $G[S\cup\{v\}]$ containing $v$
has neighbourhood $N_{H_S}(v)$.
\end{observation}
\begin{proof}
This component consists of $v$ and precisely those components of $G[S]$
with a neighbour of $v$. Its neighbours are the remaining neighbours of
$v$ in $G$ together with the remaining neighbours of these components.
All other components are unchanged.
\end{proof}

\begin{lemma}\label{lem:fillgrid}
Let $G$ be planar, and let $S\subseteq V$ be such that $|N_G(C)|\le k$
for each component $C$ of $G[S]$. In polynomial time we can construct a
planar graph $P$ with $O(kn)$ vertices such that $\tw(P)\le k$ if and
only if $\tw(H_S)\le k$.
\end{lemma}
\begin{proof}
Take a plane embedding of $G$. Contract each component $C$ of $G[S]$
to one vertex. Remove loops and multiple copies of edges. Consider such
a contracted vertex, and let $v_1,\ldots,v_m$ be its neighbours in the
order in which they occur around the vertex. If $m=0$, delete the
vertex. Otherwise replace it by a grid with $m$ columns and $k+2$ rows,
joining $v_i$ to the first vertex of column $i$, $1\le i\le m$.
See Figure~\ref{fig:fillgrid}. This can be done in a small neighbourhood
of the contracted vertex. Thus we obtain a planar graph $P$. As the
sum of the degrees of the contracted vertices is $O(n)$, the bound
on the number of vertices follows.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
% The same four neighbours before and after the replacement.
\foreach \x/\v in {0/1,1/2,2/3,3/4}{
  \draw[slate] (\x,2.22)--(1.5,.51);
  \fill[ink] (\x,2.22) circle (1.65pt) node[above=2pt] {$v_{\v}$};
}
\node[draw=ink,fill=cool,circle,inner sep=3pt] at (1.5,.51) {$C$};
\draw[ink,->,thick] (3.17,1.17)--(4.05,1.17);
\begin{scope}[xshift=4.4cm]
  \foreach \x/\v/\clr in {0/1/rust,1/2/linecol,2/3/linecol,3/4/sea}{
    \draw[\clr,line width=1.1pt] (\x,2.22)--(\x,.12);
    \fill[ink] (\x,2.22) circle (1.65pt) node[above=2pt] {$v_{\v}$};
  }
  \foreach \i in {0,...,5}{
    \pgfmathsetmacro{\yy}{.12+.34*\i}
    \draw[pine,line width=.9pt] (0,\yy)--(3,\yy);
    \foreach \x/\clr in {0/rust,1/ink,2/ink,3/sea}{
      \fill[\clr] (\x,\yy) circle (1.45pt);
    }
  }
\end{scope}
% In the decomposition tree each connected column gives a subtree.
\begin{scope}[xshift=9.15cm]
  \foreach \x/\f/\c/\lab in {0/warm/rust/1,4.35/cool/sea/4}{
    \fill[\f,rounded corners=5pt] (\x-.71,.36) rectangle (\x+.71,1.97);
    \draw[\c,line width=1pt] (\x-.4,1.7)--(\x,1.16)--(\x+.4,1.7)
            (\x-.39,.62)--(\x,1.16)--(\x+.39,.62);
    \foreach \a/\b in {-.4/1.7,.4/1.7,-.39/.62,.39/.62,0/1.16}{
      \fill[\c] (\x+\a,\b) circle (1.8pt);
    }
    \node[above,\c] at (\x,1.98) {$T_{\lab}$};
  }
  \draw[common] (.4,1.7)--(1.55,1.17)--(2.79,1.17)--(3.95,1.7);
  \fill[pine] (1.55,1.17) circle (2.1pt) node[above] {$z$};
  \fill[pine] (2.79,1.17) circle (2.1pt);
  \node[pine,align=center] at (2.17,.43) {path used by\\every row subtree};
\end{scope}
\end{tikzpicture}
\caption{A contracted component and the grid replacing it for $k=4$.
If the subtrees of the first and last columns were disjoint (right),
the bag at $z$ would have to meet all six rows.}\label{fig:fillgrid}
\end{figure}

Suppose first that we have a tree decomposition of $H_S$ of width at
most $k$. By Observation~\ref{obs:subtree} there is a bag containing
$v_1,\ldots,v_m$. At this bag attach a path, with first bag
$\{v_1,\ldots,v_m\}$. Regard these vertices as the zeroth row of the
grid. To replace a row by the next row, consider the columns from left
to right. Add the new vertex of the column and then remove the old one,
using a new bag for each operation. Each row occurs in a bag, and the
two ends of each edge between successive rows occur together in a bag.
The largest new bag has $m+1\le k+1$ vertices. Repeating this for all
components gives the required tree decomposition of $P$.

Conversely, let $(\mathcal X,T)$ be a tree decomposition of $P$ of width
at most $k$. For column $i$, let $T_i$ be the subtree of $T$ formed by
the nodes whose bags contain a vertex of the column. We claim that
$T_i$ and $T_j$ have a node in common for all $i$ and $j$. Otherwise,
as each row meets both columns, the subtree belonging to each row
contains the path from $T_i$ to $T_j$. A bag on this path contains at
least one vertex of each of the $k+2$ rows, a contradiction.

Now replace in each bag each vertex of column $i$ by $v_i$. The nodes
with $v_i$ in their bags still form a subtree, as the edge joining $v_i$
to the column is covered by a bag. By the claim, every pair $v_i,v_j$
occurs together in some bag. Doing this for all grids gives a tree
decomposition of $H_S$ of width at most $k$.
\end{proof}

\begin{lemma}\label{lem:construct}
Given a planar graph $G$ with $\tw(G)\le k$, $1\le k\le n$, a tree
decomposition of $G$ of width at most $k$ can be found with polynomial
additional work and at most $n(n+1)/2$ calls to an algorithm for
\pntw, on graphs with $O(kn)$ vertices and with the same $k$.
\end{lemma}
\begin{proof}
Initially $S=\varnothing$. As long as $S\ne V$, perform the following
step. For the vertices $v$ of degree at most $k$ in $H_S$, test in
turn whether $\tw(H_{S\cup\{v\}})\le k$. As soon as this is the case,
record $v$ and $N_{H_S}(v)$, add $v$ to $S$, and start the next step.

We have $\tw(H_S)\le k$ throughout. Also each component of $G[S]$
has at most $k$ neighbours. Indeed, by Observation~\ref{obs:torso},
the latter property holds even for each set $S\cup\{v\}$ considered
in a test, by the condition on the degree of $v$. Thus each test can
be made by applying Lemma~\ref{lem:fillgrid} to the original graph $G$
and the set $S\cup\{v\}$, and making one call to the given algorithm.

To see that a suitable $v$ always exists, consider a tree decomposition
of $H_S$ of width at most $k$ with a minimum number of bags. Take a
vertex of a leaf bag which does not belong to the neighbouring bag.
If there is only one bag, take any vertex. All neighbours of this vertex
are in the same bag. Thus its degree is at most $k$, and the removal
of the vertex from the bag gives a tree decomposition of the graph
obtained by eliminating the vertex.

Finally, consider the vertices in reverse order, starting with one empty
bag. When considering $v$, its recorded neighbours form a clique and
hence are contained in a bag. Attach to this bag a new bag consisting of
$v$ and its recorded neighbours. This gives the required decomposition.
The number of calls is at most $n+(n-1)+\cdots+1$.
\end{proof}

\subsection{Reduction to triconnected graphs}

We shall use the following standard reduction (see e.g.~\cite{bk06}).
We include the argument since both our algorithms have to find a tree
decomposition.

\begin{lemma}\label{lem:tricon}
In polynomial time we can find minors $G_1,\ldots,G_r$ of $G$, with
$\sum_i |V(G_i)|=O(n)$, such that each $G_i$ is triconnected or has at
most three vertices, and $\tw(G)=\max_i\tw(G_i)$. Given tree
decompositions of the $G_i$ we can find in polynomial time a tree
decomposition of $G$ of width at most the maximum of their widths.
\end{lemma}
\begin{proof}
Split the graph into connected components, and split connected
components at cut vertices. Suppose $v,w$ form a separator of a
biconnected graph. Divide the components obtained by deleting $v,w$
into two nonempty groups. Add $v,w$ and the edge $vw$ to each of
the two parts, keeping all original edges in each part. Each part is
a minor, as there is a path from $v$ to $w$ with all its internal
vertices in the other part. Also, each part is biconnected.

In the reverse direction, join the two trees by an edge between bags
containing $v$ and $w$. At a cut vertex use bags containing that vertex,
and for different components take arbitrary bags. This proves the
assertions on treewidth and on constructing a tree decomposition.
The sum of the numbers of vertices of the biconnected components is
linear. In each subsequent split the two positive numbers
$|V(G_i)|-2$ for the parts add up to the corresponding number for
the graph before the split. This gives the size bound.
\end{proof}

One can use the algorithms of Hopcroft and Tarjan~\cite{ht,htplanar}
to find the triconnected components and the embeddings, respectively.
In the following we may thus assume that $G$ is a triconnected plane
graph with at least four vertices. We consider embeddings on the sphere.

\section{A characterisation of treewidth for plane graphs}\label{sec:disks}

In this section we give the result on which both algorithms are based.
For a set $X$ of edges of $G$ we are interested in the vertices which
are also incident with an edge outside $X$. We first give some notation
and a few simple properties of such sets. These properties hold for
graphs which need not be planar.

\subsection{Sets of edges}

Write $V(X)$ for the set of end points of edges in $X$, and let
$\co X=E\setminus X$. The \emph{boundary} of $X$ is
$\partial X=V(X)\cap V(\co X)$. We write
\[
           f(X)=|\partial X|,\qquad
           w(X,Y)=|\partial X\cup\partial Y|.
\]
We call these numbers the \emph{order} of $X$ and the \emph{joint order}
of $X$ and $Y$, respectively. The set of edges incident with a vertex
$v$ is called the star of $v$. We say that $v$ is mixed for $X$ if
$v\in\partial X$.

For a partition $(A,B_1,\ldots,B_q)$ of $E$, let $g(A,B_1,\ldots,B_q)$
be the number of vertices incident with edges in at least two classes.
We allow empty classes. See also~\cite{amnt,lmt}. In particular,
\[
\begin{aligned}
 g(A,B,\co{A\cup B})&=w(A,B) &&\text{if }A\cap B=\varnothing,\\
 g(A,B\setminus A,\co B)&=w(A,B) &&\text{if }A\subseteq B .
\end{aligned}
\]
Note that $f$ is symmetric and submodular. Indeed, for each nonisolated
vertex its contribution to $f(X)$ is the sum of the two indicators
that its star meets $X$ and $\co X$, minus one. Both indicators are
submodular.

The following simple counting argument is useful also when there are
more than two classes.

\begin{lemma}\label{lem:erase}
Let two colourings of the edges be given. In each colouring one colour
is called blank. For each edge which is nonblank in both colourings,
change its colour to blank in both. The sum, over the two colourings,
of the numbers of vertices incident with edges of different colours
does not increase. In counting, blank is considered a colour.
\end{lemma}
\begin{proof}
Consider a vertex which is counted in the first colouring after the
change, but was not counted before the change. All edges incident
with this vertex previously had the same nonblank colour in the first
colouring. Hence, in the second colouring, some were blank and some
were nonblank, and now all are blank. Thus we lose this vertex in the
second count. The other case is symmetric. See Figure~\ref{fig:erase}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.51cm]
\foreach \p/\k in {0/0,10/1}{
 \begin{scope}[shift={(\p,0)}]
 \foreach \x in {1,...,6}{
   \node[note,font=\footnotesize] at (\x,2.4) {$\x$};
   \foreach \y in {0,1}{\draw[linecol!60,fill=pale!50,rounded corners=1.5pt] (\x-.44,\y+.06) rectangle (\x+.44,\y+.94);}
 }
 \foreach \i in {1,3}{
   \ifnum\i=1\fill[rust] (\i,1.5) circle (3.3pt);
   \else\fill[sea] (\i,1.5) ++(-3pt,-3pt) rectangle ++(6pt,6pt);\fi}
 \fill[rust] (5,.5) circle (3.3pt);
 \fill[sea] (6,.5) ++(-3pt,-3pt) rectangle ++(6pt,6pt);
 \ifnum\k=0
   \foreach \y in {.5,1.5}{\fill[rust] (2,\y) circle (3.3pt);
     \fill[sea] (4,\y) ++(-3pt,-3pt) rectangle ++(6pt,6pt);}
 \fi
 \foreach \x in {2,4}{\draw[pine,line width=1pt,rounded corners=1.4pt] (\x-.475,.005) rectangle (\x+.475,1.995);}
 \end{scope}}
\node[left,note] at (.5,1.5) {I};\node[left,note] at (.5,.5) {II};
\draw[->,ink,thick] (7.12,1)--(9.9,1) node[midway,above] {\small erase};
\end{tikzpicture}
\caption{Two colourings of six edges before and after erasure. Columns 2 and 4 are
erased. A star consisting of edges 1 and 2 becomes split in row I and ceases
to be split in row II.}\label{fig:erase}
\end{figure}

\begin{corollary}\label{lem:pushineq}
For edge sets $A,B$ we have
\begin{equation}
 f(A\setminus B)+f(B\setminus A)\le f(A)+f(B). \label{eq:posi}
\end{equation}
For every partition $(A,B_1,\ldots,B_q)$ of $E$ and every $M\subseteq E$,
\begin{equation}
 g(A\cup M,B_1\setminus M,\ldots,B_q\setminus M)+f(A\cap M)\le g(A,B_1,\ldots,B_q)+f(M). \label{eq:push}
\end{equation}
Consequently, for sets $V\subseteq W$ and every $M$,
\begin{align}
 w(V\cup M,W\cup M)&\le w(V,W)+f(M)-f(V\cap M), \label{eq:up}\\
 w(V\cap M,W\cap M)&\le w(V,W)+f(M)-f(W\cup M). \label{eq:down}
\end{align}
\end{corollary}
\begin{proof}
For~\eqref{eq:posi}, give the edges of $A$ a nonblank colour in the
first colouring, and those of $B$ a nonblank colour in the second.
For~\eqref{eq:push}, take $A$ as the blank class and the $B_i$ as the
other colour classes of the first colouring. In the second colouring
give the edges of $M$ one nonblank colour. Apply Lemma~\ref{lem:erase}.
The blank class of the first colouring becomes $A\cup M$, and the
nonblank class of the second becomes $A\cap M$.
Taking $(V,W\setminus V,\co W)$ as partition in~\eqref{eq:push} gives
\eqref{eq:up}. Taking complements gives~\eqref{eq:down}.
\end{proof}

We will also use the following inequality, which follows from
$\partial(X\cap R)\subseteq\partial X\cup\partial R$.
\begin{equation}
 w(X\cap R,Y\cap R)\le w(X,Y)+f(R). \label{eq:restriction}
\end{equation}

For $U\subseteq S$ write $[U,S]=\{Z:U\subseteq Z\subseteq S\}$.
The projection inequalities~\eqref{eq:up} and~\eqref{eq:down} are related to
the monotonicity arguments of graph searching~\cite{bs,st93}, linked tree
decompositions~\cite{thomas,bd} and shifts of separations~\cite{do}.

\begin{lemma}\label{lem:mincut}
Given $U\subseteq S\subseteq E$, we can find in polynomial time the
minimum of $f$ on $[U,S]$, and the smallest and largest sets attaining
this minimum, with respect to inclusion.
\end{lemma}
\begin{proof}
Use the usual transformation of a minimum cut problem on a hypergraph
to a network flow problem~\cite{lawler}. Take a node for each edge,
and two nodes $v^-,v^+$ for each vertex $v$. Add an arc from $v^-$
to $v^+$ of capacity one. All other arcs have capacity $n+1$.
For each edge $e$ incident with $v$ add the arcs $(e,v^-)$ and
$(v^+,e)$. Add arcs from the source to the edges in $U$, and from
the edges in $E\setminus S$ to the sink.

If the set of edge nodes on the source side is $X\in[U,S]$, the least
capacity of such a cut is precisely $f(X)$. At a mixed vertex the unit
arc must be cut, and at every other vertex we can put both nodes on
the same side as its incident edges. As the minimum is at most $n$,
no arc of capacity $n+1$ is cut. The sets attaining the minimum are
closed under intersection and union by submodularity. To find the two
extreme sets, test for each edge whether it can be left out, respectively
included, without changing the minimum.
\end{proof}

\subsection{The radial graph}\label{sec:plane}

We return to the plane graph $G$. Its radial graph $Q$ is the bipartite
graph with a node for each vertex of $G$ and a node for each face of
$G$. Two nodes are adjacent if the corresponding vertex and face are
incident. To distinguish between $G$ and $Q$, we call the edges of $Q$
\emph{spokes}, and the two types of nodes of $Q$ \emph{primal vertices}
and \emph{face nodes}. Each edge $e$ of $G$ corresponds to one
quadrilateral face of $Q$, with corners the two end points of $e$
and the two faces incident with $e$. See Figure~\ref{fig:radial}.
The radial graph is the vertex--face incidence graph used
in~\cite{bmt} to describe minimal separators, and simple cycles of $Q$
correspond to nooses~\cite{dpbf}.

We identify a subset $X$ of $E$ with the corresponding set of
quadrilaterals. Let $\gamma X$ consist of the spokes with one face
in $X$ and one in $\co X$. The primal vertices incident with these
spokes are precisely the vertices in $\partial X$. With $\sd$ denoting
symmetric difference, we have
$\gamma(X\sd Y)=\gamma X\sd\gamma Y$.

\begin{lemma}\label{lem:fill}
A set of spokes $F$ equals $\gamma X$ for some $X\subseteq E$ if and
only if every node has even degree in $F$. If so, there are exactly
two such sets $X$. They are complementary, and can be found in
polynomial time.
\end{lemma}
\begin{proof}
Going around a node, we pass an even number of times from one class
to the other. Conversely, split $F$ into simple cycles. For each cycle
take the set of quadrilaterals on one side. The symmetric difference
of the sets so obtained has boundary $F$ in $Q$. Once we have decided
whether one quadrilateral belongs to $X$, the decision for any adjacent
quadrilateral is forced. The result follows by connectivity of the dual
of $Q$.
\end{proof}

We call $X$ and $\co X$ the \emph{fillings} of $F$. We call $X$ a
\emph{disk} if $\gamma X$ is a simple cycle. In this case we also use
$X$ for the closed disk formed by the corresponding quadrilaterals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.70cm]
\fill[cool!45] (0,0)--(1.35,.93)--(2.7,0)--(1.35,-.93)--cycle;
\draw[sea,thick] (0,0)--(1.35,.93)--(2.7,0)--(1.35,-.93)--cycle;
\draw[ink,densely dashed,thick] (0,0)--(2.7,0);
\radnode{0}{0}\radnode{2.7}{0}\facenode{1.35}{.93}\facenode{1.35}{-.93}
\node[below left,inner sep=2pt] at (0,0) {$u$};
\node[below right,inner sep=2pt] at (2.7,0) {$v$};
\node[above,inner sep=3pt] at (1.35,.93) {$F$};
\node[below,inner sep=3pt] at (1.35,-.93) {$F'$};
\end{tikzpicture}\hspace{9mm}
\begin{tikzpicture}[x=.49cm,y=.49cm,font=\footnotesize]
\foreach \p in {0,5.25}{
 \begin{scope}[shift={(\p,0)}]
 \ifdim\p pt<1pt
   \fill[sea!38] (1,1) rectangle (2,2) (2,2) rectangle (3,3);
   \node[note,below=1.5pt] at (2,0) {$X$};
 \else
   \fill[sea!38] (0,0) rectangle (4,4);
   \fill[white] (1,1) rectangle (2,2) (2,2) rectangle (3,3);
   \node[note,below=1.5pt] at (2,0) {$E\setminus X$};
 \fi
 \foreach \z in {1,2,3}{
   \draw[slate!65,thin] (0,\z)--(4,\z) (\z,0)--(\z,4);}
 \draw[ink,line width=1.15pt] (1,1) rectangle (2,2) (2,2) rectangle (3,3);
 \fill[ink] (2,2) circle (1.45pt);
 \end{scope}}
\end{tikzpicture}
\caption{The quadrilateral of an edge $uv$ incident with faces $F,F'$,
and the two fillings of a walk with a repeated node. Shading indicates
membership in the chosen filling.}\label{fig:radial}
\end{figure}

For later use we make the following convention. A \emph{diagram} $F$
is a collection of paths of $Q$, possibly with repetitions, such that
each node has even degree in the collection. Paths may have end points
of either type. In taking symmetric differences we count spokes modulo
two. We use $\len F$ for the total length of the paths, counting each
occurrence of a spoke, and $\supp(F)$ for the set of primal vertices
on these spokes. Each spoke has one primal end point and each vertex
in $\supp(F)$ has at least two incidences. Thus
\begin{equation}\label{eq:support}
   f(X)\le |\supp(F)|\le \len{F}/2
      \qquad\text{if $X$ fills $F$}.
\end{equation}
For a disk with its simple boundary both inequalities are equalities.

\subsection{Trees of disks}

If a tree has the edges of $G$ as its leaves, we can associate with
each edge of the tree a partition of $E$ into two sets, by deleting
the edge. Similarly, to a node of degree three we associate a partition
of $E$ into three sets. We refer to such a node as a \emph{fork}.
Such trees, with the bags used in the proof below, are the partitioning
trees of~\cite{mazoitsurface}. Lemma~\ref{lem:tree} is a treewidth
analogue of sphere cut decompositions~\cite{dpbf}; the three paths at a
fork form essentially a $\theta$-structure~\cite{ftvplanar}.

\begin{lemma}\label{lem:tree}
Let $h\ge 2$. Then $\tw(G)<h$ if and only if there is a tree with
leaves in one-to-one correspondence with $E$, all nonleaf nodes of
degree three, satisfying the following two conditions.
\begin{enumerate}
\item Both sets associated with each edge of the tree are disks.
\item At each fork there are three internally disjoint paths of $Q$
with the same two end points. The boundaries in $Q$ of the three sets
associated with the fork are the unions of two of these paths, one
for each pair. The three paths together contain at most $h$ primal
vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose first that we have such a tree. For a leaf corresponding to
$vw$ take the bag $\{v,w\}$. For a fork take the primal vertices on
the three paths. A vertex belongs to the latter bag if and only if
it is incident with edges in at least two of the three sets associated
with the fork. Hence, for each vertex $v$, the bags containing $v$
are precisely those in the subtree spanned by the leaves corresponding
to edges incident with $v$. This proves one implication.

Suppose now that $(\mathcal X,T)$ is a tree decomposition of $G$ with
$|X_i|\le h$ for each node $i$. For each edge $vw$ add a separate leaf
with bag $\{v,w\}$ to a node whose bag contains $v$ and $w$.

Consider a disk $A$ with $\partial A$ contained in a bag of the
original decomposition. We show that, if $|A|>1$, we can split $A$ into
two disks by a path in $Q$, such that the primal vertices on the path
and on $\gamma A$ together belong to one original bag. To this end,
root $T$ at a node with $\partial A$ in its bag. For each spoke of
$\gamma A$ select the added leaf corresponding to the quadrilateral
on the $A$ side of the spoke. At least two distinct leaves are selected,
as otherwise $\gamma A$ would be the boundary of one quadrilateral
on its inside.

Let $i$ be the lowest common ancestor of the selected leaves.
Each vertex of $\partial A$ belongs to the root bag and to a selected
leaf bag, and hence belongs to $X_i$. Choose a child of $i$ with a
selected leaf as descendant, allowing the child itself. Colour a
quadrilateral of $A$ red if its leaf is in the subtree rooted at this
child, and blue otherwise. Both colours occur along $\gamma A$.

Consider the spokes in the interior of $A$ separating a red and a
blue quadrilateral. The primal end point of each of these spokes
belongs to $X_i$, as the two corresponding leaves are in different
components of $T-i$. Each interior node has even degree in this set
of spokes. A boundary node has odd degree if and only if the colours
at the two consecutive boundary spokes differ. There is at least one
such node. Its component contains another odd degree node. On a path
between the two nodes, take the part between two consecutive visits
to $\gamma A$. This is the required path. See Figure~\ref{fig:split}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{scope}[shift={(0,0)}]
\draw[ink,thick] (0,1.05)--(0,.5);
\draw[rust,thick] (0,.5)--(-1,-.17);
\draw[sea,thick] (0,.5)--(1,-.17);
\foreach \x in {.40,1,1.60}{
 \draw[rust,thick] (-1,-.17)--(-\x,-.57);
 \draw[sea,thick] (1,-.17)--(\x,-.57);
 \foreach \s in {-.18,0,.18}{
   \draw[rust,line width=.6pt] (-\x,-.57)--({-\x+\s},-1.06);
   \fill[rust] ({-\x+\s},-1.06) circle (1.45pt);
   \draw[sea,line width=.6pt] (\x,-.57)--({\x+\s},-1.06);
   \fill[sea] ({\x+\s},-1.06) circle (1.45pt);
 }}
\fill[ink] (0,1.05) circle (1.9pt);
\fill[ink] (0,.5) circle (2.3pt) node[right=2pt] {$i$};
\end{scope}
\begin{scope}[shift={(3.85,-1.06)},x=1.05cm,y=.69cm]
\fill[warm] (0,0)--(2,0)--(2,1)--(3,1)--(3,2)--(4,2)--(4,3)--(0,3)--cycle;
\fill[cool] (2,0)--(6,0)--(6,3)--(4,3)--(4,2)--(3,2)--(3,1)--(2,1)--cycle;
\foreach \x in {1,...,5}{\draw[linecol] (\x,0)--(\x,3);}
\foreach \y in {1,2}{\draw[linecol] (0,\y)--(6,\y);}
\draw[ink,thick] (0,0) rectangle (6,3);
\draw[pine,line width=2.2pt] (2,0)--(2,1)--(3,1)--(3,2)--(4,2)--(4,3);
\foreach \x in {0,...,6}{\foreach \y in {0,...,3}{
\ifodd\numexpr\x+\y\relax\facenode{\x}{\y}\else\radnode{\x}{\y}\fi}}
\node[ink,above=2pt] at (4,3) {$b$};
\node[ink,below=2pt] at (2,0) {$a$};
\end{scope}
\end{tikzpicture}
\caption{A split at the lowest common ancestor $i$. The two colours come from
the branches of the decomposition. The separating path from $a$ to $b$
and the two outer arcs use $7+7-3=11$ primal vertices.}\label{fig:split}
\end{figure}

Start with the disk consisting of all quadrilaterals except one.
Its two boundary vertices in $G$ belong to a common bag. Apply the
above construction recursively, stopping at single quadrilaterals.
Attach the initially excluded quadrilateral as a third branch to the
root of the resulting binary tree. At each fork the path used for
the split and the two parts of the old boundary satisfy condition 2.
\end{proof}

\subsection{Replacing parts of a path by shortest paths}\label{sec:checkpoint}

For each unordered pair $u,v$ of nodes of $Q$ choose a shortest path
$P_{uv}$. We use the same path in both directions and take $P_{uu}$
to be empty. A \emph{division} $\pi$ of a path or cycle is obtained
by specifying nodes, called \emph{checkpoints}, cutting it into
pieces. Write $\pr P$ for the chosen shortest path between the end
points of a piece $P$. The \emph{projection} $\pr F_\pi$ is obtained
by replacing each piece $P$ of $F$ by $\pr P$. When considering a
fork we always take the common end points as checkpoints.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.76cm]
\foreach \p/\i in {0/1,5.25/2,10.5/3}{
\begin{scope}[shift={(\p,0)}]
\coordinate (a) at (0,0);\coordinate (b) at (3.45,0);
\ifnum\i=1
 \fill[warm] (a) to[out=54,in=126] (b)--cycle;
 \node[rust] at (1.725,.41) {$X$};
\fi
\ifnum\i=2
 \fill[cool] (a) to[out=-54,in=-126] (b)--cycle;
 \node[sea] at (1.725,-.41) {$Y$};
\fi
\ifnum\i=3
 \fill[mint] (a) to[out=54,in=126] (b) to[out=-126,in=-54] (a)--cycle;
 \node[pine] at (1.725,0) {$X\sd Y$};
\fi
\ifnum\i=2 \draw[ghost] (a) to[out=54,in=126] (b);
\else \draw[aline] (a) to[out=54,in=126] node[above=1pt] {$P_1$} (b);\fi
\ifnum\i=1 \draw[ghost] (a) to[out=-54,in=-126] (b);
\else \draw[bline] (a) to[out=-54,in=-126] node[below=1pt] {$P_3$} (b);\fi
\ifnum\i<3
 \draw[common] (a)--(b);
 \ifnum\i=1 \node[pine,below] at (1.72,0) {$P_2$};
 \else \node[pine,above] at (1.72,0) {$P_2$};\fi
\fi
\pointat{a}\pointat{b}
\node[left,inner sep=3pt] at (a) {$a$};\node[right,inner sep=3pt] at (b) {$b$};
\end{scope}}
\node at (4.35,0) {\large $+$};
\node at (9.6,0) {\large $=$};
\end{tikzpicture}
\caption{Cancellation of the common path $P_2$. The identity for fillings
holds also when the paths share additional nodes or spokes.}\label{fig:cancel}
\end{figure}

\begin{lemma}\label{lem:pair}
Let $P_1,P_2,P_3$ be three paths with common ends. If $X$ fills
$P_1\sd P_2$ and $Y$ fills $P_2\sd P_3$, then $X\sd Y$ fills
$P_1\sd P_3$. At a fork of Lemma~\ref{lem:tree}, divide the three paths
and project both occurrences of each piece identically. The projected
diagrams have joint support of size at most $h$, and their parity sum
is empty.
\end{lemma}
\begin{proof}
The first part follows from
$(P_1\sd P_2)\sd(P_2\sd P_3)=P_1\sd P_3$ and Lemma~\ref{lem:fill}.
For the second, each projected piece occurs twice. Count the primal
checkpoints once and add the numbers of internal primal vertices of
the pieces. Replacement by a shortest path cannot increase the latter
numbers, as $Q$ is bipartite and the end points are fixed. Before
replacement the sum is at most $h$ by Lemma~\ref{lem:tree}. Note
that intersections between the new paths cause no difficulty.
See Figure~\ref{fig:cancel}.
\end{proof}

\section{A polynomial time approximation scheme}\label{sec:approx}

In this section we prove Theorem~\ref{thm:ptas}. We first consider the
following problem. Given integers $h$ and $s$, $h\ge 2$ and
$0\le 3s\le h$, either find a tree decomposition with bags of size at
most $h+3s$, or conclude that $\tw(G)\ge h$. If both answers are
correct we may give either answer.

\subsection{A rule for combining sets of edges}\label{sec:witness}

Consider the construction of a tree as in Lemma~\ref{lem:tree}, starting
at the leaves. If we have obtained two disjoint sets of edges $A,B$,
we can join the two corresponding trees when $w(A,B)$ is sufficiently
small. We will need the following more general rule. In particular,
the sets used in this rule may have edges in common.

\begin{definition}
Let $L\ge 2$. A \emph{derivation} with bound $L$ is a sequence of
subsets of $E$. Each set in the sequence is empty, consists of one
edge, or is a set $Z$ for which two earlier sets $X,Y$ satisfy
\begin{equation}\label{eq:move}
             w(X,Y)\le L,\qquad Z\subseteq X\cup Y .
\end{equation}
We say that $Z$ is derived from $X$ and $Y$.
\end{definition}

\begin{lemma}\label{lem:realise}
Given a derivation of $E$ with bound $L$, we can find a tree
decomposition of $G$ of width at most $L-1$ in time polynomial in $n$
and the length of the derivation.
\end{lemma}
\begin{proof}
For each set $X$ in the derivation we construct a rooted binary tree.
Its leaves are labelled with distinct edges of $G$. We require that
each edge of $X$ occurs as a label. Other edges are allowed to occur
as well. For each node with two children, let $A,B$ be the sets of
labels below these children. We require
$g(A,B,\co{A\cup B})\le L$. For $X=E$ this suffices, by the first
part of the proof of Lemma~\ref{lem:tree}. For the empty set and
singletons we take the empty tree and a one-node tree, respectively.

Suppose $Z$ is derived from $X,Y$. Take copies of the two trees.
We want to retain a set $A$ of leaves of the first tree and a set $B$
of leaves of the second, with $A\cap B=\varnothing$ and
$Z\subseteq A\cup B$. Initially take $A=X$ and $B=Y\setminus X$.
Then
\[
             g(A,B,\co{A\cup B})\le w(X,Y)\le L.
\]
Indeed, a vertex counted at the left hand side is mixed for $X$ or for $Y$.

Removal of leaves can increase the number counted at an internal node.
Suppose this number becomes larger than $L$ at a node of the first tree.
Let $T$ be the set of all labels below this node before removal of any
leaves. Make the following change.
\begin{equation}\label{eq:repair}
                 (A,B)\quad\longleftarrow\quad(A\cup T,B\setminus T).
\end{equation}
Clearly, disjointness and the condition on $Z$ are preserved. We claim
that $g(A,B,\co{A\cup B})$ strictly decreases.

Apply Lemma~\ref{lem:erase}. In the first colouring, give the labels
below the two children of the node two different colours, leaving
$E\setminus T$ blank. In the second colouring, leave $A$ blank and
give $B$ and $\co{A\cup B}$ two different colours. The edges coloured
in both colourings are precisely the edges of $T\setminus A$.
After erasure the first colouring gives the partition at the node
after removal of the leaves, and the second gives the partition
after~\eqref{eq:repair}. The first count has increased from at most
$L$ to more than $L$. This proves the claim.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.87cm,font=\footnotesize]
\foreach \p/\i in {0/1,8.35/2}{
 \begin{scope}[shift={(\p,0)}]
 \ifnum\i=1
   \draw[inkline] (-1.35,-.3)--(0,.35)--(1.35,-.3);
   \draw[sea,thin,dashed] (0,.35)--(0,.79);
   \draw[ink,thin,fill=white] (-1.35,-.3)--(-2.37,-1.1)--(-.33,-1.1)--cycle;
   \draw[rust,thin,fill=warm] (1.35,-.3)--(.33,-1.1)--(2.37,-1.1)--cycle;
   \node[ink,above left,inner sep=1pt] at (-1.32,-.24) {$A$};
   \node[rust,above right,inner sep=1pt] at (1.32,-.24) {$B$};
   \node at (-1.35,-.86) {$1,\ 3$};
   \node at (1.35,-.86) {$2,\ 5$};
   \node[sea,right,inner sep=1.5pt] at (0,.71) {$4,\ 6$};
 \else
   \draw[inkline] (-1.35,-.3)--(0,.35)--(1.35,-.3);
   \draw[sea,thin,dashed] (0,.35)--(0,.79);
   \draw[ink,thin,fill=white] (-1.35,-.3)--(-2.8,-1.1)--(.1,-1.1)--cycle;
   \draw[rust,thin,fill=warm] (1.35,-.3)--(.7,-1.1)--(2,-1.1)--cycle;
   \node[ink,above left,inner sep=1pt] at (-1.32,-.24) {$A\cup T$};
   \node[rust,above right,inner sep=1pt] at (1.32,-.24) {$B\setminus T$};
   \node at (-1.35,-.86) {$1,\ 2,\ 3,\ 4$};
   \node at (1.35,-.86) {$5$};
   \node[sea,right,inner sep=1.5pt] at (0,.71) {$6$};
 \fi
 \fill[ink] (0,.35) circle (1.8pt);
 \end{scope}}
\draw[ink,thick,->] (2.65,-.42)--(5.36,-.42) node[midway,above] {$T=\{1,2,3,4\}$};
\end{tikzpicture}
\caption{The repair~\eqref{eq:repair} with the edge numbers and colours
of Figure~\ref{fig:erase}. The dashed branch contains edges outside
the join. Edge 2 moves to the first tree and edge 4 enters it.}\label{fig:join}
\end{figure}

If necessary, apply the same operation with the roles of the trees
interchanged. In each test we use the original trees and the current
sets $A,B$. By the claim, at most $L$ operations are made. Now delete
the unwanted leaves, discard empty subtrees, suppress nodes with one
child, and join the resulting nonempty trees at a new root if both
are nonempty. See Figure~\ref{fig:join}. Each tree stored has at most
$|E|$ leaves. This proves also the assertion on the running time.
\end{proof}

\subsection{The marking algorithm}\label{sec:ptas-mark}

Let $d=\max\{1,s\}$ and $m=2\lceil h/d\rceil+2$. Form a list $\mathcal L$
of sets of edges as follows. For each closed walk in $Q$ consisting
of at most $2m$ of the fixed shortest paths, put both its fillings
on the list. We include the empty walk and remove duplicates.
In particular $\varnothing$, $E$, and all sets consisting of one
edge belong to $\mathcal L$.

\begin{enumerate}
\item Mark the empty set and all sets consisting of one edge.
\item For each pair $X,\co X\in\mathcal L$ with $f(X)\le s$, choose
one of the two sets and mark it.
\item As long as possible, mark an unmarked $Z\in\mathcal L$ which can
be derived by~\eqref{eq:move} from two marked sets with $L=h+s$.
\end{enumerate}

It is important that in step 2 we are free to choose either set. We
shall use this freedom in Section~\ref{sec:trim}.

\begin{lemma}\label{lem:mark}
If $\tw(G)<h$, then $E$ is marked by the marking algorithm, independently
of the choices in step 2.
\end{lemma}
\begin{proof}
Suppose $E$ is not marked. If $X,\co X\in\mathcal L$ and $f(X)\le h+s$,
at most one of $X$ and $\co X$ is marked, as otherwise we can derive
$E$ from these two sets. Thus, if $f(X)\le s$, precisely one is marked.

We first associate a set $C(P)$ of edges of $G$ with each piece $P$
of at most $d$ spokes of a simple path. We shall have
$\gamma C(P)=P\sd\pr P$. For a single spoke put $C(P)=\varnothing$.
Otherwise $d=s\ge 2$. Take a convex polygon with the nodes of $P$
in their order as vertices. Triangulate this polygon in an arbitrary
way. For a side or diagonal with end points $u,v$ take the path $P_{uv}$
in $Q$.

The closed walk corresponding to a triangle has length at most $2s$.
To see this, let $u,v,w$ be its vertices in their order on $P$.
Both $P_{uw}$ and the concatenation of $P_{uv}$ and $P_{vw}$ have
length at most the length of the part of $P$ from $u$ to $w$. Thus,
by~\eqref{eq:support}, precisely one filling of the triangle is marked.
Take for $C(P)$ the symmetric difference of the marked fillings of
all triangles. Each diagonal is used twice. This gives the required
identity for $\gamma C(P)$.

We claim that the choice of the triangulation is immaterial.
Consider two adjacent triangles and replace their common diagonal by
the other diagonal of the quadrangle. See Figure~\ref{fig:flip}.
In either triangulation the symmetric difference of the two marked
fillings is marked by step 3, as the joint order is at most $2s$
and the boundary is given by four fixed paths. The two results are
fillings of the same walk, so they must be equal. By successive
replacements we can make all diagonals incident with the first vertex.
Indeed, as long as this is not the case, a triangle at this vertex
has a diagonal as opposite side, and replacing this diagonal increases
the degree of the vertex. This proves the claim. In particular, we
obtain the same set when traversing $P$ in the other direction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,line join=round]
\foreach \p in {0,3.8}{
\begin{scope}[shift={(\p,0)}]
\coordinate (u) at (0,0);\coordinate (x) at (.38,1.10);
\coordinate (y) at (1.90,1.10);\coordinate (v) at (2.35,0);
\fill[cool] (u)--(x)--(y)--(v)--cycle;
\ifdim\p pt<1pt
\fill[warm] (u)--(x)--(y)--cycle;\draw[pine,line width=1.35pt] (u)--(y);
\else
\fill[warm] (x)--(y)--(v)--cycle;\draw[pine,line width=1.35pt] (x)--(v);
\fi
\draw[ink,thick] (u)--(x)--(y)--(v)--cycle;
\foreach \k in {u,x,y,v}{\fill[ink] (\k) circle (1.65pt);}
\node[below] at (u) {$u$};\node[above] at (x) {$x$};
\node[above] at (y) {$y$};\node[below] at (v) {$v$};
\end{scope}}
\draw[<->,ink,thick] (2.65,.53)--(3.47,.53);
\end{tikzpicture}
\caption{A diagonal flip. Both pairs of marked fillings sum to a marked
filling of the same four-path boundary, even if the corresponding radial
paths intersect.}\label{fig:flip}
\end{figure}

Now let $X$ be a disk with $f(X)\le h$, and let $\pi$ be a division of
its boundary into pieces of length at most $d$. Put
\[
                  X_\pi=X\sd\bigsd_{P\in\pi}C(P).
\]
Note that $X_\pi$ fills the projection of $\gamma X$. Suppose we split
a piece with end points $u,v$ at a node $x$. We can choose the above
triangulation so that $u,x,v$ form a triangle. Thus the change in
$X_\pi$ is precisely the marked filling of this triangle. See
Figure~\ref{fig:insert}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \p/\i in {0/1,5.25/2,10.5/3}{
\begin{scope}[shift={(\p,0)}]
\coordinate (u) at (0,0);\coordinate (v) at (3.5,0);
\coordinate (l) at (.27,.86);\coordinate (r) at (3.23,.86);
\coordinate (x) at (1.75,1.52);
\ifnum\i=2
 \draw[ghost] (u)--(l)--(x)--(r)--(v);
\else
 \fill[cool] (u)--(l)--(x)--cycle;
 \fill[cool] (x)--(r)--(v)--cycle;
 \draw[inkline] (u)--(l)--(x)--(r)--(v);
 \pointat{l}\pointat{r}
\fi
\ifnum\i<3
 \fill[warm] (u)--(x)--(v)--cycle;
 \draw[aline] (u)--(v);
\else
 \draw[ghost] (u)--(v);
\fi
\ifnum\i=1
 \draw[sea,thin] (u)--(x)--(v);
\else
 \draw[common] (u)--(x)--(v);
\fi
\foreach \z in {u,x,v}{\pointat{\z}}
\node[below] at (u) {$u$};\node[above] at (x) {$x$};\node[below] at (v) {$v$};
\end{scope}}
\node at (4.38,.67) {\large $+$};\node at (9.63,.67) {\large $=$};
\end{tikzpicture}
\caption{Inserting $x$ at the base of a triangulated piece. The two
subpolygons have the same triangles on both sides of the comparison.}\label{fig:insert}
\end{figure}

As the projected walk has length at most $2h$, we can derive either
of the two sets from the other and the marked filling of the triangle
with bound $h+s$. Consequently, for any two divisions $\pi,\pi'$ with
at most $m$ pieces each, $X_\pi$ is marked if and only if $X_{\pi'}$
is marked. Indeed, first add all checkpoints of $\pi'$ and then remove
the superfluous checkpoints of $\pi$. Each intermediate division has at
most $2m$ pieces. For $s\le1$ there is nothing to prove, as each piece
then consists of one spoke.

Finally, take a tree as in Lemma~\ref{lem:tree}, rooted at a leaf
corresponding to an edge $e$. At each fork divide each of the three
paths of length $a$ into $\lceil a/d\rceil$ pieces of length at most
$d$. Use the same division for the two occurrences of a path. Each
cycle has at most $m$ pieces. If the two children correspond to
$X_1,X_2$, and $X=X_1\cup X_2$, then
\[
                (X_1)_{\pi_1}\sd (X_2)_{\pi_2}=X_\pi ,
\]
as the sets $C(P)$ belonging to the common path occur twice.
By Lemma~\ref{lem:pair}, the joint order of the two sets on the left
is at most $h$.

It follows by induction from the leaves upwards that $X_\pi$ is marked
for each subtree. At a leaf we start with the four single spokes of
a quadrilateral. When passing from one fork to the next we can change
the division, as shown above. At the root we thus obtain a mark for
$E\setminus\{e\}$ by again taking four single spokes. As $\{e\}$ is
marked, $E$ is marked, a contradiction.
\end{proof}

\subsection{Constructing a tree decomposition}\label{sec:trim}

It remains to show how to obtain a derivation of $E$. The difficulty
is that in step 2 we marked sets without having derived them.
We shall apply the marking algorithm several times, each time making
the choices in step 2 for a particular subset $R$ of $E$. Compare
the use of recursion on separators in~\cite{gm13,reed92,clpps}.
Here we can dispense with a balance condition.

\begin{lemma}\label{lem:trim}
Let $\varnothing\ne R\subseteq E$, $f(R)\le2s$. In polynomial time in
$n$ and $|\mathcal L|$ we can make the choices in step 2 and find
pairwise disjoint proper subsets $R_1,\ldots,R_p$ of $R$, of order at
most $2s$ each, such that all the sets $R\cap Y$, with $Y$ chosen in
step 2, can be derived from $\varnothing,R_1,\ldots,R_p$ with bound
$h+3s$.
\end{lemma}
\begin{proof}
Choose a set disjoint from $R$ whenever possible. Otherwise both
intersections are proper subsets of $R$. We have
\[
             f(R\cap Y)+f(R\setminus Y)\le f(R)+2f(Y)\le4s .
\]
Indeed, each vertex mixed for $Y$ is counted at most twice, and at
all other vertices the contribution on the left equals the contribution
to $f(R)$. Choose the set giving the smaller order.

As long as two of the resulting sets $A,B$ intersect, replace $A$
by $A\setminus B$ or $B$ by $B\setminus A$, choosing a replacement
of order at most $2s$. This is possible by~\eqref{eq:posi}. Each time
the sum of the cardinalities decreases. We obtain the sets
$R_1,\ldots,R_p$ by omitting empty sets. Undo the replacements in
reverse order. For example, we can derive $A$ from $A\setminus B$ and $B$
with bound $4s\le h+3s$. See Figure~\ref{fig:trim}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.75cm,y=.54cm]
\foreach \p in {0,10}{
\begin{scope}[shift={(\p,0)}]
\fill[cool] (2,0) rectangle (6,.84);
\draw[sea,thick] (2,0) rectangle (6,.84);
\node[sea] at (4,.42) {$B$};
\ifnum\p=0
\draw[rust,thick,fill=warm] (0,1.02) rectangle (4,1.86);
\node[rust] at (2,1.44) {$A$};
\else
\draw[rust,thick,fill=warm] (0,1.02) rectangle (2,1.86);
\node[rust] at (1,1.44) {$A\setminus B$};
\draw[rust,dashed] (2,1.02)--(4,1.02)--(4,1.86)--(2,1.86);
\fi
\draw[slate,thin,dotted] (2,-.12)--(2,1.02) (4,.84)--(4,2.09);
\end{scope}}
\draw[->,ink,thick] (6.6,1.31)--(9.4,1.31) node[midway,above,inner sep=2pt] {trim};
\draw[<-,ink,thick] (6.6,.59)--(9.4,.59) node[midway,below,inner sep=2pt] {undo};
\end{tikzpicture}
\caption{Trimming two requests and undoing the operation. The dashed
part of $A$ remains available in $B$. The same $B$ can be used again.}\label{fig:trim}
\end{figure}

\begin{proposition}\label{prop:trial}
In $n^{O(h/d)}$ time we can either find a tree decomposition of width
at most $h+3s-1$, or conclude correctly that $\tw(G)\ge h$.
\end{proposition}
\begin{proof}
We give a recursive procedure with parameter $R\subseteq E$, $f(R)\le2s$.
It constructs a derivation of $R$ with bound $h+3s$, or reports that
$\tw(G)\ge h$. Initially take $R=E$.

If $|R|\le1$ we are done. Otherwise use Lemma~\ref{lem:trim} and call
the procedure recursively for $R_1,\ldots,R_p$. If a call reports
$\tw(G)\ge h$, return this answer. We can now derive $R\cap Y$ for
each $Y$ chosen in step 2. Run the marking algorithm with these choices.
If $E$ is not marked, return $\tw(G)\ge h$, by Lemma~\ref{lem:mark}.
For each marked $X$, in the order in which the sets were marked, derive
$X\cap R$. For steps 1 and 2 we already have these sets. For step 3,
intersection with $R$ preserves the inclusion in~\eqref{eq:move}, and
by~\eqref{eq:restriction} the joint order is at most
$h+s+f(R)\le h+3s$. Thus we obtain $E\cap R=R$.
Apply Lemma~\ref{lem:realise} to the resulting derivation of $E$.

Each chosen shortest path is specified by two nodes. Thus the list has
size $n^{O(m)}$. We can implement step 3 by repeatedly considering
triples of sets on the list, recording for each new mark the two sets
used to obtain it. At each depth of the recursion the nonempty sets
$R$ are disjoint, and the depth is at most $|E|$. Thus the total work
is polynomial in $n$ and the size of the list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ptas}]
If necessary, round $\eps$ down to a power of two, decreasing it by a
factor of less than two. Apply Lemma~\ref{lem:tricon}. For each resulting
graph $G_i$ with more than three vertices, apply Proposition~\ref{prop:trial}
for $h=2,3,\ldots$, with $s=\lfloor\eps(h-1)/3\rfloor$, until a tree
decomposition is found. This happens for some $h\le\tw(G_i)+1$.
The width of this tree decomposition is at most
\[
                h-1+3s\le(1+\eps)(h-1)\le(1+\eps)\tw(G_i).
\]
As $h/\max\{1,s\}=O(1/\eps)$, we have the stated time bound. Deal
with the remaining graphs directly and combine the tree decompositions
by Lemma~\ref{lem:tricon}.
\end{proof}

\section{An algorithm using linear equations}\label{sec:equations}

We now turn to the proof of Theorem~\ref{thm:exact}. In view of
Lemma~\ref{lem:construct} it suffices to give an algorithm for the
decision problem. We suppose $2\le K\le n$. All computations with
variables $y_X$ in the remainder of this paper are over the field
$\FF_2$.

We first give an algorithm with a running time of $n^{O(K)}$.
This time bound is of course well known. The reason for giving the
algorithm is that we will obtain our faster algorithm by omitting most
of its variables and adding a number of equations for the variables
that remain.

\subsection{The first algorithm}

For each $X\subseteq E$ with $f(X)\le K$, introduce a variable $y_X$.
Take the following equations.
\begin{equation}
 y_\varnothing=0,\qquad y_E=1,\qquad y_{\{e\}}=0\ \ (e\in E),\qquad
 y_X+y_Y=y_{X\sd Y}\ \ \text{if } w(X,Y)\le K. \label{eq:ordinary}
\end{equation}
We call these the \emph{ordinary equations}. Note that
$y_X+y_{\co X}=1$, by taking $Y=\co X$ in the last equation.

Recall that two sets of vertices \emph{touch} if they intersect or
there is an edge with one end in each set. A \emph{bramble} is a
family of pairwise touching connected sets of vertices. The order of
a bramble is the smallest cardinality of a set of vertices meeting
each member of the bramble. We use the result of Seymour and
Thomas~\cite{st93} that a graph of treewidth at least $K$ has a
bramble of order larger than $K$.

\begin{lemma}\label{lem:bramble}
If $\tw(G)\ge K$, the system~\eqref{eq:ordinary} has a solution.
\end{lemma}
\begin{proof}
Let $\mathcal B$ be a bramble of order larger than $K$. For each $X$
with $f(X)\le K$, choose a member $B$ of $\mathcal B$ which does not
meet $\partial X$. By connectivity all edges incident with vertices of
$B$ belong to $X$, or all belong to $\co X$. In the first case set
$y_X=1$, and in the second case set $y_X=0$. As any two members of
$\mathcal B$ touch, the choice of $B$ is immaterial.

The equations for $\varnothing$ and $E$ hold trivially. For $X=\{e\}$
both end points of $e$ belong to $\partial X$, as the minimum degree
is at least three. Thus $y_{\{e\}}=0$. If $w(X,Y)\le K$, take a member
of $\mathcal B$ avoiding $\partial X\cup\partial Y$. We can use this
same member for $X,Y$ and $X\sd Y$, giving the last equation.
\end{proof}

For this particular solution we call a set $X$ \emph{winning} if
$y_X=1$, and \emph{losing} otherwise. Equivalently, $X$ is winning if
some member of the bramble has all its incident edges in $X$. Thus a
superset of a winning set is winning whenever its order is at most $K$.
Compare the orientation of separations by tangles~\cite{gm10,do},
and, for plane graphs, the choice of an inside for each short cycle of
the radial graph by a slope~\cite{gm11,ratcatcher}.

For the converse we use the following slightly stronger statement.
By an incident disk at a fork we mean the set of leaves in one of the
three branches at the fork.

\begin{lemma}\label{lem:full}
Let $\tw(G)<K$, and take a tree as in Lemma~\ref{lem:tree} with $h=K$.
It is impossible to assign to each incidence of a fork and a branch
a value in $\FF_2$ such that
\begin{enumerate}
\item the three values at each fork sum to one,
\item the two values at the ends of each internal edge sum to one, and
\item the value for a branch consisting of one leaf is zero.
\end{enumerate}
In particular, the system~\eqref{eq:ordinary} has no solution.
\end{lemma}
\begin{proof}
Let the number of forks be $q$. Add the $q$ equations in part 1.
By parts 2 and 3, the sum on the left equals the number of internal
edges, i.e., $q-1$. The sum on the right is $q$, a contradiction.
Now suppose we have a solution of~\eqref{eq:ordinary}. Assign to
each incidence the value $y_X$ of the corresponding disk $X$.
At a fork the three sets partition $E$ and their boundaries together
have at most $K$ vertices. Thus their values sum to $y_E=1$.
The other two conditions follow from the equations for complementary
sets and singletons.
\end{proof}

\begin{lemma}\label{lem:small}
For each nonnegative integer $u$ we can list all sets $X\subseteq E$
with $f(X)\le u$ in $n^{O(u+1)}$ time.
\end{lemma}
\begin{proof}
Try each set $U$ of at most $u$ vertices as $\partial X$. For each
component of $G-U$, either all edges incident with the component are
in $X$, or none of them are. If $|U|\le 2$ there is at most one
component. Otherwise each component has at least three neighbours in
$U$, by triconnectivity. Contracting components and deleting loops,
parallel edges and edges inside $U$ gives a simple bipartite planar
graph. If there are $p$ components, then $3p\le 2(p+|U|)-4$.
There are also $O(u)$ edges with both ends in $U$. Try the two
possibilities for each component and for each of these edges, and
check whether the boundary is $U$.
\end{proof}

It follows that the system can be constructed and solved by Gaussian
elimination in $n^{O(K)}$ time. By Lemmas~\ref{lem:bramble}
and~\ref{lem:full} we answer yes if and only if the system is inconsistent.

\subsection{Additional equations}\label{sec:anchor}

Suppose that $P=X\sd Y$ and that $f(X),f(Y),f(P)\le K$. We want to
use the equation $y_X+y_Y=y_P$ also in certain cases where
$w(X,Y)>K$. We have to show that a solution still exists when
$\tw(G)\ge K$. For this purpose we consider only the solution of
Lemma~\ref{lem:bramble}, for a fixed bramble of order larger than $K$.

Let $1\le D\le K/2$ and $H=K-D$. Of the two sets $X$ and $\co X$
precisely one is winning. We call $X$ \emph{anchored} if this winning
set contains a winning subset of order at most $H$. Clearly $X$ is
anchored if and only if $\co X$ is anchored.

\begin{lemma}\label{lem:new}
Suppose $X,P,X\sd P$ have orders at most $K$, and the winning side of $X$
contains a winning subset $C$ of order at most $H=K-D$. Then
\[
  |\partial P\setminus\partial X|\le D
  \quad\Longrightarrow\quad y_X+y_P=y_{X\sd P}.
\]
\end{lemma}
\begin{proof}
At most $K$ vertices belong to
$\partial C\cup(\partial P\setminus\partial X)$. Take a member of
the bramble avoiding these vertices. All its incident edges belong
to $C$. Thus it also avoids $\partial X$, and hence $\partial P$.
See Figure~\ref{fig:new}. Use this member to determine all three
values, as in the proof of Lemma~\ref{lem:bramble}.
\end{proof}

\begin{figure}[htbp]
\centering
\scalebox{1.25}{%
\begin{tikzpicture}[x=1cm,y=.8cm]
\fill[cool] (0,0) rectangle (4.72,2.1);
\fill[warm] (3.15,0) to[out=140,in=-70] (3.05,2.1)--(4.72,2.1)--(4.72,0)--cycle;
\draw[aline] (3.15,0) to[out=140,in=-70] (3.05,2.1);
\draw[common,fill=mint] (1.3,1.05) ellipse (1.09 and .78);
\node at (.8,1.12) {$C$};
\node[rust] at (3.99,1.36) {$\co X$};
\node[sea] at (2.43,.29) {$X$};
\draw[ink,thick,dashed] (1.83,-.1)--(2.17,2.2) node[above] {$\partial P$};
\draw[ink,thick] (1.04,.74)--(1.46,1.37)--(1.57,.96);
\foreach \x/\y in {1.04/.74,1.46/1.37,1.57/.96}{\radnode{\x}{\y}}
\end{tikzpicture}%
}
\caption{The winning side of $X$ contains a winning $C$ of order at most
$K-D$. A bramble member avoiding $\partial C$ lies on that side, so only
the vertices of $\partial P$ outside $\partial X$ need to be avoided in addition.}\label{fig:new}
\end{figure}

The following lemma enables us to apply the preceding lemma repeatedly.

\begin{lemma}\label{lem:one}
Let $X,Y$ of order at most $K$ both minimise $f$ on $[X\cap Y,X\cup Y]$.
If $X$ is anchored and $f(X\sd Y)\le D$, then $Y$ is anchored.
\end{lemma}
\begin{proof}
Complement both sets if necessary so that $X$ wins. Put $P=X\sd Y$.
The member in the proof of Lemma~\ref{lem:new} has its incident edges
in a winning $C\subseteq X$ of order at most $H$ and on the winning
side of $Y$. If $Y$ wins this witnesses that $C\cap Y$ wins. Moreover,
\[
 f(C\cap Y)\le f(C)+f(Y)-f(C\cup Y)\le H
\]
since $C\cup Y$ is in the interval. If $Y$ loses, the same member
witnesses a win for $X\setminus Y=X\cap P$, and
\[
 f(X\cap P)\le f(P)+f(X)-f(X\cup Y)\le D\le H .
\]
\end{proof}

\begin{remark}
The condition on $X$ cannot simply be omitted in Lemma~\ref{lem:new}.
Take $K=3$, $D=1$, and let $G$ be the complete graph on $u,v,a,b$,
with the bramble consisting of the four singleton vertex sets. Take
$X=\{ua,ub\}$, $P=\{uv\}$ and $Y=X\cup P$. Then $X$ and $Y$ both
minimise $f$ on $[X,Y]$, and $\partial P\setminus\partial X=\{v\}$.
However $y_X=y_P=0$ and $y_Y=1$, as is seen by taking the bramble
members $\{v\},\{a\},\{u\}$, respectively.
\end{remark}

We next consider the case that $P$ consists of many small changes in
different parts of the graph. The following lemma does not use planarity.

\begin{lemma}\label{lem:indep}
Fix a bramble of order greater than $K$. Let $W_1,\ldots,W_m$ be losing sets of order at
most $u$ such that no vertex is incident with edges of two of them. Let $X,Y$ be sets of
order at most $K$ that agree outside $\bigcup_iW_i$, and suppose that the winning side of
each of $X$ and $Y$ contains a winning set of order at most $K-u$. Then $y_X=y_Y$.
\end{lemma}
\begin{proof}
Starting with $X$, consider $W_1,\ldots,W_m$ in this order. At $W_i$
replace the current set by a set of minimum order agreeing with it
outside $W_i$. In case of a tie take the lexicographically first
choice on $W_i$, for some fixed ordering of the edges. Perform the
same operations starting with $Y$.

Note that the results of these two procedures are equal. Indeed, the
choice made at $W_i$ depends only on the stars incident with $W_i$.
These stars meet no other $W_j$, so the two procedures make the same
choice at $W_i$. Also the order never increases.

We claim that the value is preserved at each operation. Suppose the
winning side before an operation contains a winning set $C$ of order
at most $K-u$. Let $M$ be the same side after the operation. By
symmetry $M$ has minimum order subject to the condition outside $W_i$.
As $C\cup M$ satisfies this condition,
\[
 f(C\cap M)\le f(C)+f(M)-f(C\cup M)\le f(C).
\]
Take a member of the bramble avoiding $\partial C\cup\partial W_i$.
Its incident edges belong to $C$ and do not belong to $W_i$. Thus
they belong to $C\cap M$. Hence $M$ is winning and again contains a
winning subset of order at most $K-u$. This proves the claim by
induction, and hence the lemma.
\end{proof}

\begin{lemma}\label{lem:scattered}
Let $P=X\sd Y$ and suppose $X,Y,P$ have order at most $K$. Suppose $X$
is anchored, $1\le u\le D$, $f(Y)\le K-u$, and every component of
$\gamma P$ contains at most $u$ primal vertices. Then $y_X+y_Y=y_P$.
\end{lemma}
\begin{proof}
Take a member $B$ of the bramble avoiding $\partial P$. If necessary
replace $Y$ by $\co Y$ and $P$ by $\co P$, so that $P$ is losing.
This does not change the assertion. Choose the point at infinity in
a quadrilateral corresponding to an edge incident with $B$. The
vertices of $B$ and the interiors of all their incident quadrilaterals
lie in the unbounded region of the complement of $\gamma P$, by
connectivity and the choice of $B$.

For each component of $\gamma P$ take its union with all its bounded
faces. Two of the closed sets obtained in this way are disjoint or
one contains the other, since either component lies in a single face
of the other. Consider the maximal sets, and let $W_1,\ldots,W_m$
be the corresponding sets of quadrilaterals. They have disjoint
incident stars, order at most $u$, and are losing, as witnessed by $B$.
Outside their union $X$ and $Y$ agree. The winning side of $X$ contains
a winning subset of order at most $H\le K-u$. For $Y$ we can take
the winning side itself. Lemma~\ref{lem:indep} gives $y_X=y_Y$.
\end{proof}

\subsection{The system used by the algorithm}\label{sec:tests}

Let $\cM$ be a list of subsets of $E$ of order at most $K$, closed
under complementation and containing $\varnothing$ and $E$. The
construction of $\cM$ is given in Section~\ref{sec:system}. For the
moment the list can be arbitrary.

\begin{enumerate}
\item Take the variables $y_X$, $X\in\cM$, and all ordinary equations
for which the variables occur on this list.
\item For $X\in\cM$ apply the procedure of Section~\ref{sec:continuations}
to $X$ and $\co X$. If both calls succeed, mark $X$ and $\co X$.
\item While possible, mark an unmarked $Y\in\cM$ for which there is
a marked $X$ such that $f(X\sd Y)\le D$ and both $X,Y$ minimise $f$
on $[X\cap Y,X\cup Y]$. Use Lemma~\ref{lem:mincut} for this test.
\item For each marked $X$ and each $Y\in\cM$ with $P=X\sd Y\in\cM$,
add the equation
\begin{equation}\label{eq:extra}
        y_X+y_Y=y_P
\end{equation}
if at least one of the following conditions holds.
\begin{enumerate}
\item $|\partial P\setminus\partial X|\le D$.
\item $f(Y)\le K-u$ and each connected component of $\gamma P$ contains
at most $u$ primal vertices.
\end{enumerate}
\end{enumerate}

We shall prove that the sets marked in step 2 are anchored for each
bramble of order larger than $K$. By Lemma~\ref{lem:one} this then
holds also for the sets marked in step 3. Thus, by Lemmas~\ref{lem:new}
and~\ref{lem:scattered}, the solution of Lemma~\ref{lem:bramble}
satisfies all equations. We do not need that every solution is
obtained from a bramble.

\subsection{Choice of constants}\label{sec:params}

We give explicit constants to avoid rounding problems. No attempt has
been made to obtain small constants. The parameters $s,d$ used below
are independent of those of Section~\ref{sec:approx}. Take
\begin{equation}\label{eq:params}
\begin{gathered}
   d=\lfloor\sqrt K/64\rfloor,\qquad
   b=\lfloor d^{3/2}\rfloor,\qquad D=1000d,\qquad H=K-D,\\
   u=2d,\qquad s_0=3D,\qquad s=5D,\qquad \tau=10^6d .
\end{gathered}
\end{equation}
If $d<10^6$ use the full ordinary system. Then $K$ is bounded by an
absolute constant, and Lemmas~\ref{lem:bramble}--\ref{lem:small} suffice.
Henceforth $d\ge10^6$. In particular
\begin{equation}\label{eq:margins}
 4096d^2\le K<4096(d+1)^2,\quad
 3003b<K/100,\quad 2002d^2<K,\quad 5D\le H .
\end{equation}
The parameters $s_0,s$ are used in the recursive procedure in the
next section. Note that $b$ can be much larger than $d$. We shall
use $b$ to bound the length of certain subpaths, but we need never
enumerate arbitrary paths of length $b$.

\section{Finding continuations}\label{sec:continuations}

In this section we give the algorithm used in step 2 of
Section~\ref{sec:tests}. The algorithm has to fulfil two requirements.
A set which is marked must be anchored for every bramble of order
larger than $K$. On the other hand, we must be able to show that
certain sets are indeed marked, in the case that $\tw(G)<K$.

\subsection{Paths of edges of large order}

Call a set of order at most $K$ \emph{tight} if its order is larger
than $H$, and \emph{light} otherwise. We use the same terminology for
the corresponding edges in a tree of disks.

\begin{definition}
A \emph{$J$-sweep} is a sequence $A_0\subsetneq A_1\subsetneq\cdots
\subsetneq A_r$ of sets of edges with $w(A_{i-1},A_i)\le J$ for
$1\le i\le r$. The sets $A_i\setminus A_{i-1}$ are the increments.
The \emph{cap} of the sweep is the largest order of an increment,
or zero if $r=0$. A sweep without further qualification is a $K$-sweep.
\end{definition}

\begin{definition}
A set $Y$ of order at most $K$ is \emph{terminal} if $f(Y)\le H$
or there is a partition $(Y,B_1,\ldots,B_q)$ of $E$ with
$g(Y,B_1,\ldots,B_q)\le K$ and $f(B_i)\le H$, $1\le i\le q$.
A \emph{right continuation} of $X$ is a sweep from $X$ to a terminal
set. A \emph{left continuation} is a right continuation of $\co X$.
If both exist with cap at most $c$, we call $X$ \emph{accessible
with cap $c$}.
\end{definition}

For related problems on monotone homotopies see~\cite{cdo}.

\begin{lemma}\label{lem:tight}
In a tree as in Lemma~\ref{lem:tree} with $h=K$, the tight edges form
vertex-disjoint paths. Each tight disk is accessible with cap $2D+2$.
Both continuations can be chosen to consist of disks, ending at a
fork with two light branches.
\end{lemma}
\begin{proof}
Consider a fork and its three paths in $Q$. For each of the three
disks, the vertices of the bag which are not on the boundary of the
disk are exactly the internal primal vertices of the opposite path.
For a tight disk there are fewer than $D$ such vertices. Hence, if two
of the disks are tight, the third has order at most $2D+2\le H$.
As each leaf edge is light, this proves the first assertion.

Follow a path of tight edges, starting at the given edge. At each edge
take the set of leaves on the side already visited. Two successive
sets have their boundaries in a common bag, and their difference is
the third disk at the corresponding fork. At the last fork the two
other branches are light. This gives one continuation. Following the
path in the other direction gives the other one. See Figure~\ref{fig:sweep}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm]
\begin{scope}
\fill[cool] (0,0) to[out=54,in=126] (4.35,0) ..controls (3.3,-1.02) and (1.05,-1.02).. (0,0);
\fill[warm] (0,0) ..controls (1.05,-1.02) and (3.3,-1.02).. (4.35,0)
 ..controls (3.55,-2.62) and (.8,-2.62)..(0,0);
\draw[common] (0,0) to[out=54,in=126] node[above] {common path} (4.35,0);
\draw[aline] (0,0) ..controls (1.05,-1.02) and (3.3,-1.02).. (4.35,0);
\draw[bline] (0,0) ..controls (.8,-2.62) and (3.55,-2.62).. (4.35,0);
\node at (2.18,.18) {$X$};\node[rust] at (2.18,-1.34) {$F$};
\pointat{0,0}\pointat{4.35,0}
\end{scope}
\begin{scope}[shift={(6.65,0)}]
\draw[common] (0,0)--(7.5,0);
\foreach \x in {0,2.5,5,7.5}{\draw[inkline] (\x,0)--(\x,-.88);\radnode{\x}{0}}
\draw[inkline] (0,0)--(-.68,.64) (7.5,0)--(8.18,.64);
\draw[aline] (2.5,0)--(2.5,-.88) node[below] {$F$};
\foreach \x/\lab in {1.25/X,3.75/{X\cup F},6.25/Y}
{\draw[->,pine] (\x-.47,.35)--(\x+.47,.35);\node[above] at (\x,.4) {$\lab$};}
\node[below,note] at (6,-1.03) {end fork};
\draw[->,slate] (6.85,-1.14)--(7.45,-.18);
\end{scope}
\end{tikzpicture}
\caption{The tight disks along a path. Passing the second fork adds $F$
to $X$. At the last fork the two light branches partition $\co Y$.}\label{fig:sweep}
\end{figure}

\begin{lemma}\label{lem:accessible}
If $X$ is accessible with cap $H$, then $X$ is anchored for each
bramble of order larger than $K$.
\end{lemma}
\begin{proof}
By symmetry suppose $X$ is winning. Take a sweep from $\co X$ to
a terminal set $Y$. This partitions $X$ into the increments and
$\co Y$. If $Y$ is tight replace $\co Y$ by the classes $B_i$ in
the definition of a terminal set. Each class of the resulting partition
of $X$ has order at most $H$. Now use the ordinary equations for
successive sets of the sweep and, if necessary, for successive unions
of classes of the terminal partition. The latter equations hold as
all boundaries involved are contained in the set of at most $K$
vertices counted by $g$. Thus the values of the classes sum to
$y_X=1$. At least one of them is winning.
\end{proof}

\subsection{A property of sweeps}

The following operation will be used a number of times. In applying
it we always remove consecutive repetitions from a sequence.

\begin{lemma}\label{lem:push}
Let $A_0,\ldots,A_r$ be a $J$-sweep.
\begin{enumerate}
\item If $A_0\subseteq M$ and $M$ minimises $f$ on $[A_0,M]$, the
sets $A_i\cup M$ form a $J$-sweep starting at $M$. If the given
sweep is a right continuation, the new one is a right continuation
of $M$.
\item If $M\subseteq A_r$ and $M$ minimises $f$ on $[M,A_r]$, the
sets $A_i\cap M$ form a $J$-sweep ending at $M$.
\end{enumerate}
In both cases the cap does not increase.
\end{lemma}
\begin{proof}
Write $X=A_0$ and $Y=A_r$. Consider first the union operation.
For a step $A\subsetneq B$ of the sweep, $A\cap M\in[X,M]$, so $w(A\cup M,B\cup M)\le
w(A,B)$ by~\eqref{eq:up}. The same holds for the partition at the terminal set,
by~\eqref{eq:push} applied with the terminal set as first class. An increment or a terminal
class $F$ is disjoint from $X$, so $M\setminus F\in[X,M]$ and, by~\eqref{eq:posi},
\[
 f(F\setminus M)\le f(F)+f(M)-f(M\setminus F)\le f(F).
\]
If the terminal set $Y$ has $f(Y)\le H$, then $f(Y\cup M)\le f(Y)+f(M)-f(Y\cap M)\le f(Y)$.
For the second statement, a step $A\subsetneq B\subseteq Y$ satisfies $M\subseteq B\cup
M\subseteq Y$. Hence~\eqref{eq:down} bounds the projected joint order by $w(A,B)\le J$. For
$F=B\setminus A$, submodularity gives $f(F\cap M)\le f(F)+f(M)-f(F\cup M)\le f(F)$ since
$F\cup M\subseteq Y$. This argument uses no relation between $J$ and $K$.
\end{proof}

\subsection{The algorithm for finding a continuation}\label{sec:search}

We can now state precisely which problem we solve. The difference
between the two bounds on the cap will be used in the recursion.

\begin{lemma}\label{lem:search}
For $s_0+2D=s\le H$ as in~\eqref{eq:params}, given a set $X$ of order at most $K$, one can in time $n^{O(s+D)}$
either find a right continuation of $X$ of cap at most $s$, or report correctly that $X$ has
no right continuation of cap at most $s_0$.
\end{lemma}

\begin{proof}
First note that we can test in $n^{O(D)}$ time whether $A$ is terminal.
If $f(A)>H$, try all sets $B_A$ of at most $K$ vertices containing
$\partial A$. There are at most $D$ additional vertices to choose.
Place two edges of $\co A$ in the same class if they have a common
end point outside $B_A$, and take the transitive closure. Test whether
each class has order at most $H$. If so, we have the required partition.
Conversely, given such a partition, take for $B_A$ the vertices counted
by $g$. Each class found by the test is contained in a class of the
partition. Each of its boundary vertices lies in $B_A$ and thus also
on the boundary of the latter class.

Secondly, we can list all sets $T=A\cup F$, where
$\varnothing\ne F\subseteq\co A$, $f(F)\le s$, and $w(A,T)\le K$,
in $n^{O(s)}$ time by Lemma~\ref{lem:small}. We call the step from
$A$ to such a $T$ a \emph{direct step}.

\emph{The recursive procedure.}
Suppose that $A$ is not terminal. We try to find a sweep starting at
$A$ and ending at a terminal set or at a proper superset of $A$ of
order at most $f(A)$. In the latter case we can start again from the
set found. The main point of the proof is that we need not try all
possible such supersets.

In a recursive call we have in addition $p$ distinct vertices outside
$V(A)$, each with a specified incident edge. We call the vertices
\emph{pins}. Let $P$ be the set of specified edges. An edge may be
specified twice. The rank $r$ of the call and a bound $c(A)$ are
given by
\[
           r=f(A)+p\le K,\qquad c(A)=s_0+2(f(A)-H).
\]
We distinguish three possible results of a call.
\begin{enumerate}
\item \emph{Success.} We have found a right continuation of $A$ of cap
at most $s$.
\item \emph{Extension.} We have found a sweep of cap at most $s$ from
$A$ to a set $M\supsetneq A$ with $P\subseteq M$ and
$f(M)=\min_{[A\cup P,M]}f\le r$.
\item \emph{Failure.} Neither result has been obtained.
\end{enumerate}

We call a sweep \emph{promised} for the call if it starts at $A$, has
cap at most $c(A)$, has a first step $A\subsetneq B$ with $P\subseteq B$
and all pins mixed for $B$, and ends at a terminal set or a set of
order at most $r$. We shall show that a call for which there is a
promised sweep does not return failure.

Suppose we have reached a set $T\supsetneq A$, with $P\subseteq T$
and $f(T)\le r$. Let $\operatorname{lower}(T)$ be the largest minimiser
of $f$ on $[A\cup P,T]$. This set properly contains $A$. For $p>0$
this follows from $P\ne\varnothing$ and $P\cap A=\varnothing$.
For $p=0$, either the minimum is less than $f(A)$ or $T$ attains the
minimum. We can find the set by Lemma~\ref{lem:mincut}. By part 2
of Lemma~\ref{lem:push} we can intersect the sweep with this set.

The following procedure returns an extension by giving its last set.
In the notation for a call we keep the pins together with their
specified edges. When testing inclusion in a set of edges we use only
the specified edges. The corresponding sweeps are kept, concatenated
and intersected as described above.
\begin{small}
\begin{verbatim}
Advance(A, P)
    if A is terminal, return success
    if some direct step A -> T has P in T and f(T) <= r
        return lower(T)
    if r = K, return failure
    for each unused vertex q outside V(A) and incident edge e
        T = Advance(A, P + (q,e))
        while T is a set with f(T) > r
            T = Advance(T, no pins)
        if T is success, return success
        if T is a set, return lower(T)
    return failure
\end{verbatim}
\end{small}

\emph{Correctness of the recursion.}
First consider the effect of using an extension $M$ returned by a call.
Let $M$ be an extension returned for $(A,P)$ and take a promised sweep with first step
$A\subsetneq B$. Replace each set of this sweep by its union with $M$. From $B$ on, the proof of Lemma~\ref{lem:push}
applies, because the intersections with $M$ contain $A\cup P$ and $M$ minimises on $[A\cup
P,M]$. For later increments $F'$ we have $M\setminus F'\supseteq A\cup P$, so their projected
orders do not increase either. For the first step, a vertex that is mixed for $B\cup M$ and
not for $M$ has no incident edge in $M$. It is mixed for $B$ and not for $A$, and it is not a
pin, since every pin has an edge in $M$. All $p$ pins are mixed for $B$ and not for $A$.
Hence
\[
 w(M,B\cup M)\le f(M)+|\partial B\setminus\partial A|-p\le w(A,B)
\]
when $f(M)\le r$. With $F=B\setminus A$,
\[
 f(B\setminus M)\le f(F)+f(M)-f(M\setminus F)\le f(F)+2p,
\]
because adding the at most $p$ chosen edges to $M\setminus F$ gives a member of $[A\cup
P,M]$, and adding an edge raises the order by at most two.

Let $u$ be the cap of the promised sweep. After repetitions are suppressed, the projected
sweep has cap at most $u+2p$. Its endpoint is terminal if the old endpoint was terminal, and
otherwise has order at most that of the old endpoint, by the projection argument from $B$
onwards. We use two consequences.
\begin{itemize}
\item If $f(M)=r$ and $M$ is nonterminal, then $u+2p\le c(A)+2p=c(M)$. This is the case in
which a recursive call must continue at the same rank.
\item With no pins the projected cap is at most $u$, even if the order drops. In particular a
continuation of cap at most $s_0$ retains this bound.
\end{itemize}
When $f(M)<r$ the estimate need not give a cap of $c(M)$. A caller that has reached its
target order can return without making that inference.

We now prove the assertion about failure by induction on $K-r$.
Let $A\subsetneq B$ be the first step of a promised sweep. If the
direct step test fails, then $f(B)>r$. Indeed, otherwise $B$ itself
satisfies the test, as $c(A)\le s$. This is impossible for $r=K$,
proving the basis of the induction.

Suppose $r<K$. There is a vertex of $\partial B$ outside $\partial A$
which is not a pin. As $A\subseteq B$, it is outside $V(A)$. For
this vertex and an incident edge in $B$ the same sweep is promised
for the recursive call with one more pin. Thus this call of rank $r+1$
does not fail. If it returns an extension $T$ with $f(T)\le r$, we
are done. Otherwise $f(T)=r+1$. If $T$ is terminal the next call
succeeds. If not, the first consequence above, applied to the call
with $p+1$ pins, gives a sweep from $T$, of cap at most $c(T)$,
ending at a terminal set or a set of order at most $r+1$.
For the latter case note that a promised sweep for the parent ended
at order at most $r$ unless it ended at a terminal set. Hence the
projected sweep ends at order at most $r$ or at a terminal set and
has a proper step when $T$ is nonterminal.

Thus the unpinned call in the while loop has a promised sweep.
The same reasoning applies to each further extension of order $r+1$,
by the second consequence above. Each call in the loop has rank $r+1$
and by induction does not fail. As each extension strictly increases
the set, we eventually obtain success or an extension of order at
most $r$. This proves the assertion.

Start the algorithm with a call without pins at $X$. Repeat with each
returned extension. A right continuation of cap at most $s_0$ gives a
promised sweep at the first nonterminal call. By the second consequence
it continues to give one at each subsequent nonterminal call, since
$c(A)\ge s_0$ for such calls.

\emph{Time analysis.}
There are at most $|E|+1$ calls at the outermost level. Each call
tries at most $2|E|$ new incidences and makes at most $|E|+2$ recursive
calls for each incidence. All calls made in one execution of the
while loop are at the same depth in the recursion tree. At each
nonterminal call $H<r\le K$, and a recursive call increases the rank
by one unless it immediately terminates. Thus the depth is at most
$D+1$. There are $n^{O(D)}$ calls, each taking $n^{O(s+D)}$ time
apart from its recursive calls. This proves the lemma.
\end{proof}

\begin{corollary}\label{lem:sound}
For every list $\cM$ as in Section~\ref{sec:tests}, if $\tw(G)\ge K$
then the restricted system is consistent. Every listed set accessible
with cap $s_0$ is marked.
\end{corollary}
\begin{proof}
If both calls in step 2 succeed, we have continuations on both sides
with cap at most $s\le H$. Apply Lemma~\ref{lem:accessible} and the
argument following step 4 of Section~\ref{sec:tests}. Conversely, for
a listed set accessible with cap $s_0$, both calls succeed by
Lemma~\ref{lem:search}.
\end{proof}

\section{Which sets of edges do we have to consider?}\label{sec:division}

By Corollary~\ref{lem:sound}, if $\tw(G)\ge K$ we obtain the correct
answer for \emph{any} choice of the list $\cM$. Suppose now that
$\tw(G)<K$. Fix a tree as in Lemma~\ref{lem:tree} with $h=K$.
We call the disks belonging to this particular tree \emph{true disks}.
Of course, we do not know this tree when executing the algorithm.

Suppose we have a solution of the system of Section~\ref{sec:tests}.
If all true disks belong to $\cM$, we have a contradiction by
Lemma~\ref{lem:full}. It suffices, however, that we can associate
with each true disk a sum of variables and a constant such that the
resulting values satisfy the three conditions of that lemma. We show
how to do this in the following sections.

We use three types of sets for $\cM$, always including the complements
and omitting sets of order larger than $K$.
\begin{enumerate}
\item All sets of order at most $s=5D$.
\item Fillings of diagrams consisting of $O(d)$ fixed shortest paths
of length at most $d$. In particular we may specify individual spokes.
\item Certain disks specified by $O(d)$ pairs of nodes of $Q$ and
an integer between $0$ and $2d$ or one of two special choices for
each pair. These sets are described in Section~\ref{sec:lift}.
\end{enumerate}
In using the notation $O(d)$ we refer only to the descriptions needed
in the proof. In Section~\ref{sec:bounds} we give one explicit bound
which suffices for all of them.

\subsection{The value associated with a division}

Fix an edge $e_0$ of $G$. For an even set $F$ of spokes denote by
$[F]$ the filling not containing $e_0$. Write $z(F)=y_{[F]}$ if
$[F]\in\cM$. For a diagram, use the set of spokes occurring an odd
number of times. Note that $[F\sd F']=[F]\sd[F']$, as the right hand
side is a filling of $F\sd F'$ and does not contain $e_0$. Also, by
the equation for complements, for each $X\in\cM$ we have
\begin{equation}\label{eq:normal}
             y_X=z(\gamma X)+\mathbf 1_{\{e_0\in X\}} .
\end{equation}

Let $\pi$ be a division of a diagram $F$ into $O(d)$ pieces, each of
length at most $d$. Consider the following expression, provided the
projected diagram has a filling of order at most $K$.
\begin{equation}\label{eq:phi}
        \Phi_\pi(F)=z(\pr F_\pi)+\sum_{P\in\pi}z(P\sd\pr P).
\end{equation}
The first term belongs to the second type of set above. Each term in
the summation is a \emph{correction} and belongs to the first type,
as $P$ and $\pr P$ have total length at most $2d$. We can thus use
\eqref{eq:phi} even if $[F]\notin\cM$. In the following, equality of
two expressions means that they are equal for each solution of the
equations under consideration.

\begin{lemma}\label{lem:div}
The following identities use only ordinary equations.
\begin{enumerate}
\item If $\len F\le2(K-2d)$, expression~\eqref{eq:phi} is independent
of the division into $O(d)$ pieces of length at most $d$, for fixed
path occurrences. Write $\Phi(F)$ for this common expression.
\item Suppose the pieces of a collection of diagrams are paired, with the
two members of each pair identical up to reversal and projected alike.
If the projected diagrams together use at most $K$ primal vertices,
their expressions sum to zero. Here the total number of pieces is $O(d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider first the insertion of one checkpoint, splitting $P$ into
$P_1$ and $P_2$. The old projection uses at most $K-2d$ primal
vertices. The two new shortest paths introduce at most $d$ more.
Hence by~\eqref{eq:ordinary} the sum of the two projection terms equals
\[
                 z(\pr P\sd\pr P_1\sd\pr P_2).
\]
On adding the three corrections for $P,P_1,P_2$ we obtain precisely
the same expression. Indeed the three diagrams have total order at
most $3d$, so we may use the ordinary equations for the partial sums.
Thus the value does not change. Given two divisions, take the common
refinement obtained by using both sets of checkpoints. We can also
split at the end points of paths if the same occurrences are grouped
into paths in different ways.

For the second assertion, each projected path occurs twice. Add the
projection terms one at a time. Each partial sum is represented by
the concatenation of the lists of paths used so far. The joint order
at each addition is at most $K$ by assumption. Thus the sum of all
projection terms is $z(\varnothing)=0$. Each correction occurs twice.
\end{proof}

We give separately a consequence which will be useful when several
parts of a path are replaced.

\begin{lemma}\label{lem:exchange}
Let $W'$ be obtained from a diagram $W$ by deleting path occurrences
and inserting paths of total length $a$. Let $J$ consist of the deleted
and inserted paths together. Suppose each of $W,W',J$ has length at
most $2(K-2d)$, that $\len W+a\le 2K$, and that the unchanged, deleted
and inserted paths admit aligned divisions into $O(d)$ pieces of length
at most $d$. Then
\[
                        \Phi(W)+\Phi(W')=\Phi(J).
\]
\end{lemma}
\begin{proof}
Take the same division for the two occurrences of each unchanged path,
and also for each path which is deleted or inserted and its occurrence
in $J$. There are at most $\len W/2$ primal vertices on the projection
of $W$. A primal vertex of the projected union which is not on this
projection has at least two incidences in the projection of $W'$,
both with inserted paths. There are at most $a/2$ such vertices.
As $(\len W+a)/2\le K$, the result follows from Lemma~\ref{lem:div}.
\end{proof}

\subsection{The case of a tight disk}\label{sec:sepdef}

At a fork we can take the same division on both occurrences of each
path. The three expressions then sum to zero, by Lemmas~\ref{lem:pair}
and~\ref{lem:div}. We still have to consider what happens at the two
ends of an edge of the tree. For a light disk the first part of
Lemma~\ref{lem:div} gives equality of the two expressions. For a tight
disk the insertion of even one checkpoint may give a joint order
larger than $K$.

We distinguish two cases. In the first case we can shorten the cycle
sufficiently to use Lemma~\ref{lem:div}. This case is dealt with in
Section~\ref{sec:packets}. In the second case we use the following
type of division.

\begin{definition}\label{def:layout}
A \emph{layout} is a cyclic sequence of fixed spokes and blocks. A
block specifies two nodes at distance at least one and at most $d$,
and represents any shortest path between the two nodes. There is
at least one fixed spoke, and successive blocks are separated by at
least one fixed spoke. The end points of the fixed spokes are called
fixed nodes. A \emph{completion} is obtained by choosing a path for
each block. We call the layout \emph{separated} if the following hold.
\begin{enumerate}
\item At least one completion is a simple cycle.
\item A path of a block contains no fixed nodes other than its end points.
\item Paths of different blocks are vertex-disjoint in $Q$.
\end{enumerate}
\end{definition}

Note that all completions of a separated layout are simple cycles of
the same length. By choosing the inside at one fixed spoke we can
speak of the disk given by a completion. In the \emph{canonical}
completion we use $P_{uv}$ for each block with end points $u,v$.
A layout of a cycle $F$ has $F$ as one of its completions.

We can refine a separated layout of $F$ by fixing additional spokes
of $F$. Indeed, any choices in the resulting parts of a block together
give a shortest path for the original block. In particular we can
make any given node a checkpoint by fixing an incident spoke of $F$.

\begin{lemma}\label{lem:compare}
Suppose two separated layouts of a tight cycle $F$ each have $O(d)$
entries. If the canonical fillings and the intermediate fillings obtained
by refining one block at a time to their common refinement are marked
as in Section~\ref{sec:tests}, then their expressions~\eqref{eq:phi} agree.
\end{lemma}
\begin{proof}
Take as fixed spokes the union of the two sets of fixed spokes. The
resulting common refinement has $O(d)$ entries. Consider one step in
which the canonical path $\pr P$ of a block is replaced by a path $P'$
consisting of the canonical choices in its refinement. The two paths
have the same end points and the same length, at most $d$. The filling
of $\pr P\sd P'$ has order at most $d$. As the old canonical filling
is marked, the first test for~\eqref{eq:extra} applies. Thus the
projection term changes by $z(\pr P\sd P')$.

The old correction and the corrections for the new pieces also sum
to $z(\pr P\sd P')$. Their joint support lies on $P,\pr P,P'$, of
total length at most $3d$. Hence we can use ordinary equations for
these additions. Repeat this argument for each block of each layout.
\end{proof}

In Sections~\ref{sec:intervals} and~\ref{sec:rep} we show how to obtain
the marks required in this lemma. It will suffice to find one
accessible completion of a suitable refinement.

\section{Cycles which can be shortened}\label{sec:packets}

Let $F$ be the boundary of a tight disk. Suppose that a number of
disjoint parts of $F$ can be replaced by shorter paths. There are two
things we must make sure of. Firstly, two different ways of shortening
$F$ should give the same value for $F$. Secondly, at a fork we must
be able to make the replacements in such a way that we can still
apply the second part of Lemma~\ref{lem:div}.

\subsection{Two types of shortcuts}

A \emph{shortcut} consists of one or two nonempty subpaths of a cycle
which are deleted, and paths which pair their end points and are
inserted instead. We call the deleted subpaths intervals. Denote the
diagram consisting of the deleted and inserted paths together by $J$.
Intervals in one collection of shortcuts are disjoint, including their
end points. The inserted paths are allowed to intersect each other
and the rest of the cycle.

\begin{definition}\label{def:packet}
We distinguish the following two types of shortcuts.
\begin{enumerate}
\item For a \emph{strong} shortcut let $r\le b$ be the maximum length
deleted and put $q=\min(r,d)$. The weight is $q$. For one interval the
insertion has length at most $q/4$. For two intervals the shorter has
length at least $q/16$ and the total inserted length is at most $q/64$.
\item A \emph{weak} shortcut replaces a nonshortest interval of length
$r\le d$ by the fixed shortest path. Its weight is the saving in length.
A collection of weak shortcuts must admit a partition into groups
of total deleted length at most $2d$ each. About one chosen end of each
interval take the closed ball of radius $r$ in $Q$. Balls belonging to
different groups must be disjoint.
\end{enumerate}
Call a cycle \emph{rich} if it admits a collection of either kind of
weight at least $\tau$, and \emph{sparse} otherwise. A \emph{packet}
is a collection of one kind of weight in $[D,D+d]$.
\end{definition}

The weights are chosen such that the saving in length is at least
three quarters of the weight, and the weight of a single shortcut is
at most $d$. Thus, on a rich cycle we obtain a packet by taking
successive members of a collection of weight at least $\tau$, stopping
as soon as the weight is at least $D$.

Suppose that application of a packet to $F$ gives the diagram $F'$.
We associate with $F$ the following expression, where the sum is over
the shortcuts of the packet.
\begin{equation}\label{eq:packet}
                    \Phi(F')+\sum_{J}\Phi(J).
\end{equation}

We verify that the terms in this expression are defined. For a strong
packet the length inserted is at most $(D+d)/4$. As $r\le bq/d$, the
total length deleted is at most $2b(D+d)/d=2002b$. In a weak packet
there are at most $D+d=1001d$ intervals, each of length at most $d$.
Hence the sum of the lengths deleted and inserted is at most $2002d^2$.
Also the packet saves at least $3D/4$ spokes. By~\eqref{eq:margins}
the bounds of Lemma~\ref{lem:div} hold. There are $O(d)$ paths of
total length $O(K)$, so that we can divide them into $O(d+K/d)=O(d)$
pieces. In particular we need not give all the spokes of a long
deleted interval separately.

\begin{lemma}\label{lem:packet}
Two packets for the same cycle give the same value in~\eqref{eq:packet}.
\end{lemma}
\begin{proof}
Suppose we have applied some shortcuts of the two packets, with
disjoint deleted intervals, saving at least $8d$ spokes. Adding one
more shortcut with disjoint intervals does not change the expression.
Indeed, it inserts at most $d$ spokes, so Lemma~\ref{lem:exchange}
applies. The same holds for the reverse operation. We show that by
a sequence of such operations we can pass from one packet to the
other.

In each packet form 32 groups of weight at least $30d$ by taking
shortcuts in arbitrary order, starting a new group when the required
weight is reached. Each group has weight at most $31d$, and
$32\cdot31d<D$. We need not use the remaining shortcuts.

Call two shortcuts, one from each packet, conflicting if a deleted
interval of one meets a deleted interval of the other. Give each
conflicting pair a cost equal to the smaller of the two weights.
Direct the cycle. For two intersecting intervals the first node of
one is in the other interval. Charge the cost to one such first node.
Each first node is charged at most once, as the intervals of the
other packet are disjoint. Each shortcut has at most two first nodes,
each charged at most its weight. Thus the sum of all costs is at most
$4(D+d)=4004d$.

It follows that there is a pair of groups, one from each packet,
for which the total cost is at most $4004d/32^2<4d$. For each
conflicting pair in these groups discard a shortcut of smaller weight,
breaking ties arbitrarily. In each group shortcuts of total weight
at least $26d$ remain. Remove from the first packet all shortcuts
except those retained in its group, add the retained shortcuts of the
second group, remove the first group, and complete the second packet.
In each intermediate step at least one of the two retained groups is
present. Thus the saving is always larger than $8d$, as required.
\end{proof}

We denote the value of~\eqref{eq:packet} by $\Psi(F)$. It is possible
that a cycle is sparse and still admits a packet. In this case we may
have two expressions for the same cycle.

\begin{lemma}\label{lem:transfer}
Let a tight cycle $F$ have a separated layout with $O(d)$ entries and
marked canonical fillings. Suppose a packet on $F$ has all deletion ends
among the checkpoints of the layout. Then the layout expression equals
\eqref{eq:packet} for this packet.
\end{lemma}
\begin{proof}
Apply the packet to the canonical completion $C$ of the layout, giving
$C'$. As all end points of deleted intervals are checkpoints, the
lengths deleted are the same in $C$ and in $F$. Use individual spokes
for strong insertions and one piece for each weak insertion. In both
cases the inserted paths are their own projections. Put $X=[C]$,
$Y=[C']$, and $P=X\sd Y$. Note that $f(Y)\le K-2d$.

For a strong packet the only vertices of $\partial P$ outside
$\partial X$ are on inserted paths. Hence there are at most
$(D+d)/4<D$ such vertices. For a weak packet both the deleted path
of $C$ and its replacement lie in the ball belonging to the shortcut.
Each component of $\gamma P$ therefore uses paths belonging to one
group. These paths together form a diagram of length at most $4d$,
with at most $2d$ primal vertices. In the first case we can use the
first test of Section~\ref{sec:tests}, and in the second case the
second test. Thus $z(C)+z(C')=y_P$.

All changes on $C$ together use fewer than $K$ primal vertices, by
the bounds preceding Lemma~\ref{lem:packet}. By the ordinary equations
we can thus write $y_P$ as the sum of the terms belonging to the
individual changes. Use the division of $F$ on the retained pieces in
$F'$ and on the deleted pieces in the respective $J$'s. The projected
terms give exactly the above identity. Each old correction occurs
once, and the new paths have correction zero.
\end{proof}

\subsection{The three sets at a fork}

\begin{lemma}\label{lem:shortfork}
At a fork assign $\Phi$ to light cycles, $\Psi$ to rich tight cycles
and the expression of a separated layout to sparse tight cycles.
Suppose the latter layouts have $O(d)$ entries and marked canonical
fillings, also after fixing $O(d)$ additional spokes. If the assigned
expressions are invariant under these refinements, their sum is zero.
\end{lemma}
\begin{proof}
Recall that at most two of the three cycles can be tight.
Suppose first that none of the tight cycles is rich. Make the two
common end points checkpoints. If two cycles are tight, take the
union of their fixed spokes on the common path. Choose the divisions
of the light cycles so that both occurrences of each path have the
same division. The result follows from Lemmas~\ref{lem:pair}
and~\ref{lem:div}.

Let now $F$ be a rich tight cycle. We choose a packet for $F$ in
which no deleted interval contains either common end point. If a
second cycle is tight, we require in addition that all intervals lie
on the common path. This is possible for the following reason. The
path of $F$ outside the second tight cycle has fewer than $D$ internal
primal vertices, and hence at most $2D+2$ spokes. Extend the forbidden
parts by $d$ positions in either direction. They contain at most
$2D+4d+6$ positions altogether. Each discarded shortcut has at least
a sixteenth of its weight in distinct positions in these parts.
As $16(2D+4d+6)+D+d<\tau$, we can still select a packet.

\emph{Case 1. Two cycles are tight.}
Use the same packet for both. If the second cycle is rich, we may
do this by Lemma~\ref{lem:packet}. Otherwise, fix an incident spoke
at each end point of a deleted interval and use Lemma~\ref{lem:transfer}.
Each $\Phi(J)$ now occurs twice. The remaining paths can again be
paired, with the two copies of each inserted path forming a pair.

\emph{Case 2. Only $F$ is tight.}
Each interval deleted from $F$ occurs also on one of the two light
cycles. For a shortcut whose intervals occur on the same light cycle
make the same change on this cycle. If there are two intervals on
different light cycles, choose the shorter of the two light cycles
before any changes, breaking ties consistently. Delete the interval
on the chosen cycle and add the other interval and both inserted paths.
The added interval now occurs twice, once on each of the two modified
light diagrams. See Figure~\ref{fig:transfer}.

\begin{figure}[htbp]
\centering
\scalebox{0.95}{%
\begin{tikzpicture}[x=1cm,y=.64cm,font=\footnotesize]
\foreach \p/\i in {0/1,5.25/2,10.5/3}{
\begin{scope}[shift={(\p,0)}]
\draw[inkline] (0,0)--(4,0);
\ifnum\i=1
\draw[aline] (0,0)--(1,.95)--(3,.95)--(4,0);
\draw[bline] (0,0)--(1,-.95)--(3,-.95)--(4,0);
\node[above,rust] at (2,.95) {$I_1$}; \node[below,sea] at (2,-.95) {$I_2$};
\else
\draw[aline] (0,0)--(1,.95) (3,.95)--(4,0);
\draw[bline] (0,0)--(1,-.95) (3,-.95)--(4,0);
\draw[common] (1,.95)--(1,-.95) (3,.95)--(3,-.95);
\draw[ghost] (1,.95)--(3,.95);
\ifnum\i=2
\draw[ghost] (1,-.95)--(3,-.95);
\node[above,note] at (2,.95) {shorten the rim};
\else
\draw[bline] (1,-.95)--(3,-.95);
\node[above,note] at (2,.95) {change the top};
\node[below,sea] at (2,-.95) {$I_2$ twice};
\fi\fi
\foreach \x in {1,3}{\radnode{\x}{.95}\radnode{\x}{-.95}}
\pointat{0,0}\pointat{4,0}
\end{scope}}
\node at (4.61,.12) {$\to$};\node at (9.86,.12) {$\to$};
\end{tikzpicture}%
}
\caption{A strong shortcut with intervals on different light cycles. The outer cycle loses both intervals. The upper cycle loses $I_1$ and gains $I_2$ and both vertical paths. The two remaining occurrences of $I_2$ pair.}\label{fig:transfer}
\end{figure}

By Lemma~\ref{lem:exchange} the change in the value of the light
diagram is $\Phi(J)$ in each case. To check the length condition,
note that a change of the first kind decreases the length and inserts
at most $d$ spokes. All changes of the second kind are made on the
same light cycle. The three paths at the fork have total length at
most $2K+2$, as only their common end points can have degree three.
The three cycles thus have total length at most $4K+4$. As
$\len F>2(K-D)$, the shorter light cycle has length at most $K+D+2$.
All additions of the second kind together have length at most $3003b$.
Consequently~\eqref{eq:margins} gives the required bounds. The changes
on the light diagrams cancel the terms $\Phi(J)$ of~\eqref{eq:packet}.

In both cases we have to verify that the paired paths together use
at most $K$ primal vertices after projection. Count each of the
original paths once. If an interval of length $a$ is removed from
both occurrences, at least $\lfloor(a-1)/2\rfloor$ internal primal
vertices are removed. A shorter path with the same end points has at
least two fewer spokes, by bipartiteness. For a shortcut with two
intervals at least one interval, say of length $a$, disappears from
both occurrences. The two inserted paths have total length at most
$a/4$. Thus in either case the number of primal vertices does not
increase. An interval moved to the other cycle is still counted once.
Projection cannot increase the count, as in Lemma~\ref{lem:pair}.
Apply the second part of Lemma~\ref{lem:div}.
\end{proof}

\section{A bound on the number of blocks}\label{sec:layouts}

We now consider a tight cycle $F$ for which neither type of shortcut
gives a collection of weight at least $\tau$. Recall that we call
such a cycle sparse. We count each fixed spoke and each block as one
entry of a layout.

\begin{theorem}\label{lem:layout}
Every sparse tight cycle admits a separated layout of size $O(d)$.
Any prescribed $O(d)$ spokes may be fixed in addition.
\end{theorem}

The theorem is an existence result. In the algorithm we will simply
try all descriptions with at most a given number of entries. We give
the proof in three steps. First we divide $F$ into a small number
of portions. Within each portion we make a further division, taking
shorter pieces near other portions. Finally we show that we can make
the pieces shortest paths and obtain the separation property by
fixing only $O(d)$ additional spokes.

\subsection{The first division}

Take a maximal collection of strong shortcuts with $r>d$. Each of
these has weight $d$, so there are fewer than $\tau/d$ of them. Divide
the nodes of each deleted interval into portions of $\lfloor d/100\rfloor$
consecutive nodes, except possibly for the last portion. Similarly
divide the remaining parts of the cycle into portions of $b$ nodes,
again allowing a shorter last portion. Fix the spoke between successive
portions. The number of portions is
\[
           p=O(K/b+b/d+1)=O(\sqrt d).
\]
Note that there is no strong shortcut with $r>d$ with each of its
deleted intervals contained in a portion. Indeed, even the shorter
interval of such a shortcut has at least $d/16$ spokes. Hence none of
the intervals could be in a portion obtained from one of the selected
shortcuts, contradicting maximality.

Independently, consider all strong shortcuts with $r\le d$ in order of
nonincreasing $r$. Select a shortcut if its intervals are disjoint from
those of the shortcuts already selected in this second procedure.
As each selected shortcut has weight $r$, the sum of the lengths of
the selected intervals is at most $2\tau$. For each $l\ge1$ there are
at most $2\tau/l$ intervals belonging to selected shortcuts with
$r\ge l$.

\begin{lemma}\label{lem:proximity}
Let $l$ be a power of two, $1\le l\le d/10^6$. The nodes of $F$
at distance at most $200l$ in $Q$ from a different portion can be
covered by $O(p+d/l)$ subpaths of portions, each of length $O(l)$.
\end{lemma}
\begin{proof}
For the moment remove the nodes of the intervals selected in the second
procedure for shortcuts with $r\ge l$. Take as a source each remaining
run of consecutive nodes of a portion. Split the removed parts of each
portion into groups of $l$ consecutive nodes, with possibly a smaller
last group, and take each group as a source as well. This gives
$O(p+d/l)$ disjoint connected sources.

By the two selection procedures there is no strong shortcut with
$r\ge l$ all of whose intervals are contained in remaining runs.
In particular, for two nodes at distance $a\ge l$ along one run,
the distance in $Q$ is larger than $\min\{a,d\}/4$.

Apply breadth first search simultaneously from all sources, assigning
each node to a nearest source in such a way that the nodes assigned
to any one source induce a connected subgraph. Two sources are called
adjacent if there is an edge between the corresponding subgraphs.
By contraction and planarity there are $O(p+d/l)$ pairs of adjacent
sources.

Suppose that $x$ is at distance at most $200l$ from a different
portion. On a shortest path from $x$ to this portion consider the first
node assigned to a source different from that of $x$. Its distance to
this new source is at most its distance to $x$. Thus $x$ is within
distance $400l$ of a source adjacent to its own.

Consider two such paths of length at most $400l$ between the same two
sources. If one source is a group, the two end points in the other
source have distance at most $801l$ in $Q$, and hence are at distance
$O(l)$ along this source. Suppose both sources are runs, and let
$r\ge r'$ be the distances between the respective end points along
the two runs. If $r>10^5l$, then, writing $q=\min\{r,d\}$, we have
\[
                 r'>q/4-800l>q/16,\qquad 800l<q/64 .
\]
Thus we have a strong shortcut with two intervals, a contradiction.
See Figure~\ref{fig:guards}. It follows that for each ordered pair of
adjacent sources one subpath of at most $10^5l$ spokes suffices.
\end{proof}

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.75cm]
\draw[aline] (0,0)--(1,.15)--(5,.15)--(6,0);
\draw[bline] (0,1.42)--(1,1.27)--(5,1.27)--(6,1.42);
\foreach \x/\y in {1/.15,5/.15}{
\draw[common,dashed] (\x,\y)--(\x,1.27);
\radnode{\x}{\y}\radnode{\x}{1.27}}
\node[rust,below] at (3,.15) {$r$}; \node[sea,above] at (3,1.3) {$r'$};
\begin{scope}[shift={(8.4,.74)}]
\draw[inkline] (0,0)--(6.6,0);
\draw[common] (2.53,0)--(3.92,0);
\foreach \x in {0,2.53,3.92,6.6}{\radnode{\x}{0}}
\draw[slate] (0,.26)--(0,.52)--(6.6,.52)--(6.6,.26);
\node[above] at (3.3,.52) {guard};
\node[below] at (3.23,0) {$I$};
\node[below,note] at (1.26,0) {$10m$};
\node[below,note] at (5.25,0) {$10m$};
\end{scope}
\end{tikzpicture}%
}
\caption{Two encounters between runs give a shortcut if the spans are sufficiently long (left). A piece is extended in both directions within its portion to form a guard (right).}\label{fig:guards}
\end{figure}

\subsection{The second division}

\begin{samepage}
For each node $x$ of a portion let $\rho(x)$ be the minimum of
$d/10^4$ and the distance in $Q$ from $x$ to the nearest other portion.
Go through the nodes of the portion in order. If $x$ is the first
node still to be considered, take the next
\begin{equation}\label{eq:size}
                    m=\max\{1,\lfloor\rho(x)/100\rfloor\}
\end{equation}
nodes, starting with $x$, as one piece. If fewer than $m$ nodes
remain, take all of them. Fix the spokes between consecutive pieces.
\end{samepage}

\begin{lemma}\label{lem:pieces}
The number of pieces made in the second division is $O(d)$.
\end{lemma}
\begin{proof}
There are at most $p$ shortened last pieces. If $\rho(x)=d/10^4$,
a full piece contains $\lfloor d/10^6\rfloor$ nodes. For the other
pieces group the first nodes according to $l\le m<2l$, for powers
of two $l$. Such a first node is within distance $200l$ of another
portion. On one portion consecutive first nodes in this group are
at least $l$ positions apart. By Lemma~\ref{lem:proximity} there are
$O(p+d/l)$ such nodes. Summing gives
\[
 O(p+K/d)+\sum_{\substack{l=2^i,\ i\ge0\\ l\le d/10^6}} O(p+d/l)
     =O(K/d+\sqrt d\log(2d)+d)=O(d).\qedhere
\]
\end{proof}

For each piece $I$ with at least two nodes extend $I$ in both directions
by $10m$ spokes, stopping at the ends of its portion. Use the value of
$m$ in~\eqref{eq:size} also for a shortened last piece. We call the
resulting interval $J$ the \emph{guard} of $I$. See Figure~\ref{fig:guards}.
Its length is at most $21m$. For each node $z$ of $J$,
\[
                         89m\le\rho(z)\le161m .
\]
Indeed, $100m\le\rho(x)<100(m+1)$, $m\ge2$, and the distance along
the portion from $x$ to $z$ is at most $11m$.

It follows that guards with a common node have values of $m$ differing
by a factor of less than two. If the largest of these values is $m$,
all their pieces start within $11m$ positions of the common node and
their starts are separated by at least $m/2$ positions. Only the last
piece can be shortened. Thus each node belongs to a bounded number
of guards. Colouring the intervals in order of their first nodes, we
can give the guards a constant number of colours such that guards of
one colour are disjoint.

\begin{lemma}\label{lem:excess}
Let $\delta(J)$ denote the length of $J$ minus the distance in $Q$
between its end points. Then $\sum_J\delta(J)=O(d)$.
\end{lemma}
\begin{proof}
Consider the guards of one colour with $\delta(J)>0$. Partition each
portion into consecutive groups of $d$ nodes, called buckets, with
possibly a smaller last bucket. Number the buckets of a portion
consecutively from zero. Consider guards whose first nodes are in
buckets with the same number modulo three. See Figure~\ref{fig:buckets}.

Replace each such guard by the chosen shortest path between its end
points. We claim that we have a collection of weak shortcuts, taking
as one group the guards starting in one bucket. The sum of the lengths
in a group is at most $2d$, by disjointness and the bound on the
length of a guard. Take the balls in Definition~\ref{def:packet} about
the first nodes of the guards. For different selected buckets of the
same portion the first nodes are more than $d$ positions apart. Their
distance in $Q$ is larger than $d/4$, by the first selection of strong
shortcuts. The sum of the two radii is at most $42d/10^6$. For guards
in different portions, let $m$ be the larger of the two values in
\eqref{eq:size}. The distance between their first nodes is at least
$89m$ and the sum of the radii is at most $42m$. This proves the claim.

As $F$ is sparse, the sum of $\delta(J)$ for the guards considered is
less than $\tau$. Summing over the three residue classes and the constant
number of colours gives the result.
\end{proof}

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.73cm,font=\footnotesize]
\foreach \i in {0,...,4}{
  \pgfmathsetmacro{\xx}{2.82*\i}
  \fill[pale] (\xx,0) rectangle (\xx+2.72,.88);
  \node[note] at (\xx+1.36,-.35) {bucket $\i$};}
\foreach \x/\y in {0/1.1,1.35/3.6,8.62/9.81,10.05/11.9}{
  \draw[pine,line width=2.15pt] (\x,.44)--(\y,.44);
  \fill[pine] (\x,.44) circle (2.6pt);}
\draw[slate,thin,|<->|] (0,1.26)--(2.72,1.26) node[midway,above] {$d$ nodes};
\draw[slate,thin,|<->|] (3.63,1.26)--(8.57,1.26) node[midway,above] {separate groups};
\end{tikzpicture}%
}
\caption{Disjoint guards of one colour, grouped by the bucket in which they start. The highlighted groups belong to one residue class modulo three. A guard may extend past its bucket.}\label{fig:buckets}
\end{figure}

\subsection{Obtaining a separated layout}

\begin{proof}[Proof of Theorem~\ref{lem:layout}]
For each guard $J$ consider the distances in $Q$ from its first node
to the successive nodes of $J$. Two successive distances differ by
one, as $Q$ is bipartite. Each distance from 0 to $\len J-\delta(J)$
occurs at least once. Thus at most $\delta(J)$ occurrences are repetitions,
and at most $2\delta(J)$ positions have a distance which occurs more
than once. At each such position fix both incident spokes of the cycle,
also when the position belongs to a neighbouring piece. By
Lemma~\ref{lem:excess} we fix $O(d)$ additional spokes. See
Figure~\ref{fig:levels}.

\begin{figure}[htbp]
\centering
\scalebox{0.95}{%
\begin{tikzpicture}[x=.87cm,y=.145cm,font=\footnotesize]
\draw[ghost] (1,2)--(5.3,2) (1,3)--(5.3,3) (7,6)--(11.25,6) (7,7)--(11.25,7);
\draw[common] (0,0)--(1,1) (6,4)--(7,5) (12,8)--(15,11);
\draw[aline] (1,1)--(3,3)--(4,2)--(6,4) (7,5)--(9,7)--(10,6)--(12,8);
\foreach \i/\j in {0/0,1/1,6/4,7/5,12/8,13/9,14/10,15/11}{
\fill[pine] (\i,\j) circle (2pt) node[below=2pt,pine] {$\j$};}
\foreach \i/\j in {2/2,3/3,4/2,5/3,8/6,9/7,10/6,11/7}{
\draw[rust,fill=warm,thick] (\i,\j) circle (2.4pt) node[below=2pt,rust] {$\j$};}
\end{tikzpicture}%
}
\caption{Distances along a guard of length 15 whose ends have distance 11. The levels $2,3,6,7$ occur twice, accounting for eight positions. A run of unique levels is strictly increasing.}\label{fig:levels}
\end{figure}

Also fix both spokes at each node belonging to any interval of a strong
shortcut with one interval of length at most $d$. This again costs
$O(d)$ spokes. Indeed each such interval meets a selected interval of
the second selection, belonging to a shortcut with value $r$ at least
its length. Extend both ends of each selected interval by this $r$ and
use that the sum of the weights of the selected shortcuts is less
than $\tau$.

Take the maximal nonempty sequences of unfixed spokes as blocks.
A decrease in the sequence of distances on a guard would give a
repeated distance. Thus on a block the distances increase by one at
each step and are unique on the guard. In particular the block is a
shortest path. Each shortest path between its end points has to use
exactly the same sequence of distances.

Suppose two paths belonging to different blocks have a common node.
Let $m$ be the larger of the two values in~\eqref{eq:size}. The first
nodes of the two blocks have distance at most $2m$ in $Q$. By the
lower bound $89m$ on $\rho$ for the larger guard, the blocks belong
to the same portion. Their first nodes are at most $8m$ positions
apart on this portion. Otherwise, as $d\ge10^6m$, we would have a
strong shortcut with one interval. For an interval longer than $d$
this contradicts the first selection, and for a shorter interval or
one of length $d$ both spokes at the first node would have been fixed.

Consequently both blocks are contained in the larger guard. All their
distance values are unique on this guard, and the two blocks have
disjoint sets of distance values. The same holds for any two shortest
paths replacing the blocks, a contradiction. Taking a single fixed node
instead of the second block shows in the same way that a path of a
block can contain a fixed node only at its end points.

By Lemma~\ref{lem:pieces} and the above bounds the number of fixed
spokes, and hence also the number of blocks, is $O(d)$. We can fix
further prescribed spokes by the observation following
Definition~\ref{def:layout}.
\end{proof}

\section{Representatives for the blocks of a layout}\label{sec:intervals}

Let a separated layout with $O(d)$ entries be given. For each block we
can try all possible shortest paths in $n^{O(d)}$ time. If we do this
independently for $O(d)$ blocks, the resulting bound becomes
$n^{O(d^2)}$. In this section we show how to select at most $2d+3$
paths for each block. We show in the next section that these choices
suffice, provided we are allowed to fix a number of additional spokes.

\subsection{The smallest and the largest completion}

Specify which of the two quadrilaterals incident with one of the fixed
spokes is on the inside. In this way we can consider each completion
as a disk. We order the disks by inclusion of the corresponding sets
of edges of $G$.

\begin{lemma}\label{lem:lenses}
The set of completions of a separated layout is closed under intersection
and union. Each block has an innermost and an outermost path, independent
of the choices in the other blocks. Let $L$ and $U$ be the smallest and
largest completion, respectively. Then $U\setminus L$ can be partitioned
into sets $D_i$, one for each block $i$, with the following properties.
\begin{enumerate}
\item No vertex of $G$ is incident with edges of different $D_i$.
\item Starting with $L$, we obtain a completion by adding for each $i$
one of a family of subsets of $D_i$. These choices can be made
independently and give all completions.
\item Both $\varnothing$ and $D_i$ are possible choices at $i$. The
symmetric difference of two choices at $i$ has order at most $d$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix the paths in all but one block. Let $P,P'$ be two choices for
the remaining block. Starting at the same end point, the nodes
common to $P$ and $P'$ occur in the same order, as their distances
from the starting node increase by one at every step. Consider two
successive common nodes, including face nodes in this comparison.
Between these nodes the paths coincide or form a simple cycle with
two arcs of equal length.

In the latter case the parts of the paths before and after the arcs,
together with the complementary path around the completion, lie on
the same side of the cycle. Indeed, after omission of the two common
nodes, their union is connected and misses the cycle. We call the
other closed side a \emph{lens}. The lenses have disjoint interiors.
The boundary of each other lens, except for possibly common end
points, is on the side of the complementary path, and neither lens
contains the interior of this path. See Figure~\ref{fig:lens}.

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.8cm]
\foreach \p/\i in {0/1,7.7/2}{
\begin{scope}[shift={(\p,0)}]
\fill[cool!60] (0,0)--(6,0)--(5,-.87)--(1,-.87)--cycle;
\draw[inkline] (0,0)--(1,-.87)--(5,-.87)--(6,0);
\draw[inkline] (0,0)--(.55,0) (5.45,0)--(6,0);
\foreach \a/\b in {.55/3,3/5.45}{
\fill[warm] (\a,0) to[out=43,in=137] (\b,0) to[out=-137,in=-43] (\a,0);
\ifnum\i=1
\draw[aline] (\a,0) to[out=43,in=137] (\b,0);
\draw[bline] (\a,0) to[out=-43,in=-137] (\b,0);
\else
\draw[ghost] (\a,0) to[out=43,in=137] (\b,0);
\draw[common] (\a,0) to[out=-43,in=-137] (\b,0);
\fi
\pointat{\a,0}\pointat{\b,0}}
\ifnum\i=1
\node[above,rust] at (3,.64) {outer choice};
\else
\node[above,pine] at (3,.64) {inner choice};
\fi
\end{scope}}
\end{tikzpicture}%
}
\caption{Two shortest paths for one block. The two lenses can be included or excluded independently. The complementary arc fixes the inside, here the side containing the blue region.}\label{fig:lens}
\end{figure}

Outside the lenses the two disks agree. In each lens one includes
all quadrilaterals and the other none. This follows also by taking
the symmetric difference of the boundaries of the lenses and observing
that the inside at the fixed spoke is prescribed. For each lens we
can choose either arc, as their lengths are equal. Choosing in each
case the inner arc gives the intersection and choosing the outer arc
gives the union.

The fixed spoke is on the complementary path irrespective of the
choices in the other blocks. A path belonging to another block cannot
enter a lens, since its end points are on the complementary path and
it misses the boundary of the lens. In particular lenses of different
blocks have disjoint closures. Thus we can take intersections and
unions separately in each block. As there are finitely many paths,
there is an innermost and an outermost path for each block.

Take for $D_i$ the quadrilaterals between these two paths for block
$i$. The first two properties follow immediately. For the last property
note that the symmetric difference of two choices has a boundary
given by the two paths of length at most $d$ each. Apply~\eqref{eq:support}.
\end{proof}

We give two facts about arbitrary nested disks. Write
$\ell(W)=|\gamma W|/2$ for the half-perimeter of $W$. We have
$f(W)\le\ell(W)$, with equality if $W$ is a disk.

\begin{lemma}\label{lem:disk}
For disks $S\subseteq Z$,
\[
 \min_{W\in[S,Z]}f(W)=\min_{W\in[S,Z]}\ell(W)=\min\{\ell(C):C\in[S,Z]\text{ a disk}\}.
\]
The inclusion-least minimiser of $\ell$ on $[S,Z]$ is a disk. For fixed $S$ it grows with
$Z$, and it changes only when the minimum strictly decreases.
\end{lemma}
\begin{proof}
Let $S\subseteq W\subseteq Z$. Split $\gamma W$ into simple cycles.
A path in the dual of $Q$ from a quadrilateral of $S$ to a quadrilateral
outside $Z$ crosses $\gamma W$ an odd number of times. Hence one of
the cycles separates the two quadrilaterals. All quadrilaterals of
$S$ are connected by passages across spokes outside $\gamma W$, and
the same holds for the quadrilaterals outside $Z$. Thus one side of
the cycle gives a disk $C$ in $[S,Z]$. All primal vertices on its
boundary are in $\partial W$. Consequently
\[
                   \ell(C)=f(C)\le f(W)\le\ell(W).
\]
If $W$ minimises $\ell$, no spokes of $\gamma W$ can remain outside
the separating cycle, so $W$ is itself a disk.

Now $2\ell$ is a cut function in the dual of $Q$, and hence is
submodular. If $Z\subseteq Z'$ and $C,C'$ minimise $\ell$ on
$[S,Z]$ and $[S,Z']$, respectively, then $C\cap C'$ and $C\cup C'$
also minimise $\ell$ on the respective intervals. Taking $Z=Z'$ gives
existence of a least minimiser. Taking the least minimisers gives
$C\subseteq C'$. In case of equality of the minima, $C$ is also a
minimiser on $[S,Z']$, and hence $C=C'$.
\end{proof}

\begin{lemma}\label{lem:contacts}
Let $S\subseteq Z$ be disks whose boundaries have at least two common nodes of the radial
graph. Count contacts at both vertices of $G$ and face nodes. Traverse the boundaries with
their disks on the same side. The contacts have the same cyclic order. Between successive
contacts the corresponding arcs either coincide or bound a disk in the difference. These
latter disks have disjoint interiors and partition the quadrilaterals of $Z\setminus S$.
\end{lemma}
\begin{proof}
Split the boundary of $S$ at its contacts with the boundary of $Z$.
Each resulting arc either is a common spoke or is a crosscut of $Z$,
i.e., its end points are on the boundary of $Z$ and its open part
is in the interior of $Z$. In the latter case the interior of $S$
is on one side of the crosscut. The other side contains no further
point of $\gamma S$ in its interior, and its open boundary arc on
$\gamma Z$ contains no contact, since each point of $\gamma S$ is
approached from the interior of $S$.

Thus to each arc on $\gamma S$ corresponds an arc on $\gamma Z$
with the same direction of traversal. The side containing $S$
determines the correspondence also if there are only two contacts.
The regions cut off have disjoint interiors, since no other crosscut
can lie in such a region. Removing these regions replaces the outer
arcs by the corresponding inner arcs and leaves exactly $S$.
\end{proof}

\begin{lemma}\label{lem:layoutmin}
Let $L,U$ be the extreme completions of a separated layout of order
$h$. Then
\begin{equation}\label{eq:layoutmin}
                         \min_{[L,U]} f=h .
\end{equation}
In particular, if a sequence of listed completions changes just one
block at a time and the first is marked, then all are marked.
\end{lemma}
\begin{proof}
Every disk in $[L,U]$ has each fixed spoke on its boundary, since
the two incident quadrilaterals have prescribed opposite colours.
There are at least two contact nodes with $L$, the ends of a fixed
spoke. By Lemma~\ref{lem:contacts}, the fixed spokes occur with
the same orientation and in the same cyclic order as on $L$.
Between successive fixed spokes the boundary must span the same
distance as the intervening block. A gap of zero length requires no
estimate. Thus every intermediate disk has at least $2h$ spokes,
which proves~\eqref{eq:layoutmin} by Lemma~\ref{lem:disk}.
Two completions $A,B$ both minimise $f$ on $[A\cap B,A\cup B]$.
If they differ in one block, $f(A\sd B)\le d$ by Lemma~\ref{lem:lenses},
so step 3 of Section~\ref{sec:tests} applies.
\end{proof}

\subsection{Computing the representatives}\label{sec:table}

Consider a block $I$ of length $l\le d$ of a separated layout of
order $h$. Fix the paths of all other blocks. Denote by $A_I(P)$
the completion obtained by taking $P$ in block $I$, and by $L_I^0$
and $U_I^0$ the two extreme completions with the other blocks fixed.
We order the paths of $I$ by inclusion of the sets $A_I(P)$.

For $g=0,\ldots,2d$, call $P$ \emph{eligible at $g$} if there is an
$(h+g)$-sweep from $A_I(P)$ to $U_I^0$. The intermediate sets of
the sweep need not be completions. Note that $h+g$ may be larger
than $K$. We use the table to bound the increase in joint order when
a path is changed. The order of the set to which we apply the change
can be smaller than $h$.

\begin{lemma}\label{lem:table}
The eligible paths of $I$ at $g$ have a least member $M_I(g)$,
independent of the other blocks. From it one can reach every larger
choice by an $(h+g)$-sweep of cap at most $s_0$. All entries of the
table can be computed in time $n^{O(d)}$.
\end{lemma}
\begin{proof}
Suppose $P$ and $P'$ are eligible at $g$. Take the sweep for $P$
and intersect all sets with $A_I(P')$. By Lemma~\ref{lem:layoutmin},
$A_I(P')$ minimises $f$ on $[A_I(P'),U_I^0]$. Thus we obtain, by
Lemma~\ref{lem:push}, an $(h+g)$-sweep from $A_I(P)\cap A_I(P')$
to $A_I(P')$. Append the sweep for $P'$. By Lemma~\ref{lem:lenses}
the intersection is a completion. As the outermost path is eligible,
there is a least eligible path $M_I(g)$. Intersecting its sweep with
any larger completion gives a sweep to that completion, whether or
not its path is eligible.

Consider the stars incident with $U_I^0\setminus L_I^0$. On these
stars the choices for the other blocks have no influence. On all
remaining stars the sets of a sweep agree, and the contribution to
the joint order is the same as the contribution to the order of the
initial completion. Hence the amount by which a joint order exceeds
$h$ is independent of the choices for the other blocks. The same
holds for the increments.

Let $B_I$ consist of the primal vertices of the fixed complementary arc, including
any primal ends of $I$. Thus $|B_I|\ge h-l$. At each such vertex there is a shared spoke of the two extreme
boundaries with the same side prescribed. Every set in $[L_I^0,U_I^0]$ is therefore mixed
there. Except at the two ends, both incident boundary spokes are shared and the entire star
is unchanged throughout the interval. This last assertion uses nesting and the common
interior sector at that vertex.

For any $A,A'\in[L_I^0,U_I^0]$ the boundary of $A\sd A'$ lies in $\partial A\cup\partial A'$
and misses $B_I$ apart from the two ends. Thus
\[
 f(A\sd A')\le 2+(f(A)-|B_I|)+(f(A')-|B_I|).
\]
If $f(A)\le h+2d$ and $A'$ is a reference completion with the other paths fixed, this is at
most $2+2l+2d\le4d+2$. If both orders are at most $h+2d$ it is at most $2+2l+4d\le6d+2\le s_0$, which
also bounds every increment of a table sequence.

By Lemma~\ref{lem:small} we can list all sets of order at most $4d+2$.
Take their symmetric differences with a fixed completion of the block
and retain the resulting sets in $[L_I^0,U_I^0]$ of order at most
$h+g$. We have just shown that this gives all possible sets of the
sweep. Form a directed graph on these sets with an arc from $A$ to
$A'$ if $A\subsetneq A'$ and $w(A,A')\le h+g$. By searching backwards
from $U_I^0$ we find all eligible choices. Their intersection gives
the required entry. The number of sets and the time needed to test
all pairs are $n^{O(d)}$.
\end{proof}

Note also that for two comparable completions differing in one block
we can pass directly from the smaller to the larger one with joint
order at most $h+d$. Only the internal vertices of the new path
can be added to the boundary.

\subsection{The third part of the list}\label{sec:lift}

We now specify the third type of set mentioned in
Section~\ref{sec:division}. Try each cyclic sequence of $O(d)$ fixed
spokes and pairs of end points of blocks. Check the joins, the length
bounds and the existence of a fixed spoke. Check that the canonical
completion is a simple cycle of order at most $K$. List separately
the shortest paths for each block and test the conditions in
Definition~\ref{def:layout} for each path and each pair of paths of
different blocks. This takes $n^{O(d)}$ time per sequence.

For each of the two choices of the inside, allow at each block $I$
the fixed shortest path, the innermost path, and the paths $M_I(g)$,
$0\le g\le2d$. Put the disks given by all combinations and their
complements on the list. There are at most $(2d+3)^{O(d)}=n^{O(d)}$
combinations, since $K\le n$.

\begin{corollary}\label{lem:lift}
Suppose some refinement of a separated layout of a true tight disk
admits a listed combination accessible with cap $s_0$. Then the
canonical fillings of the original layout are marked, provided the
two layouts and the intermediate descriptions fit the list bounds.
\end{corollary}
\begin{proof}
By Corollary~\ref{lem:sound} the given completion and its complement
are marked. Change the paths of the refinement one at a time to the
canonical choices. Each intermediate choice occurs in the third part
of the list. Now replace the paths in one original block at a time
by the canonical path of that block. Each intermediate disk has a
description by fixed shortest paths, and thus occurs in the second
part of the list. In each case apply Lemma~\ref{lem:layoutmin}, first
to the refined layout and then to the original layout. The argument
applies to both choices of the inside.
\end{proof}

\section{Existence of an accessible representative}\label{sec:rep}

We prove the following lemma. Recall that $s_0=3D$ and $D=1000d$.

\begin{lemma}\label{lem:rep}
Let $X$ be a true tight disk and let a separated layout of $\gamma X$
with $m$ entries be given. By fixing $O(m+D+s_0+d)$ additional spokes
we can obtain a refinement with a completion $X^\star$ such that
\begin{enumerate}
\item $X^\star\subseteq X$,
\item in each block $I$ the path of $X^\star$ is either the innermost
path or one of the paths $M_I(g)$, $0\le g\le 2d$, and
\item $X^\star$ is accessible with cap $s_0$.
\end{enumerate}
\end{lemma}

Note that the assertion is about \emph{one} completion. By
Corollary~\ref{lem:lift} this is sufficient for marking the canonical
completion whenever the descriptions fit the list bounds.

Let $h=f(X)$. By Lemma~\ref{lem:tight}, $X$ has a continuation on
each side with cap at most $s_0$. For any completion $X^\star\subseteq X$,
we immediately have the required left continuation. Indeed,
$\co{X^\star}$ minimises $f$ on $[\co X,\co{X^\star}]$ by symmetry
and Lemma~\ref{lem:layoutmin}. Take the union with $\co{X^\star}$ in
the sweep starting at $\co X$, and use Lemma~\ref{lem:push}.

If $h\le K-2d$, take the innermost path in every block. Starting at
this completion, change one block at a time back to its path in $X$.
Each step has joint order at most $h+d$ and increment of order at
most $d$. We can now use the right continuation of $X$. This proves
Lemma~\ref{lem:rep} in this case.

Suppose for the rest of the section that $h>K-2d$. We may then have
to postpone changing a block back to its original path until the
order of the set has become smaller. We first specify the sets at
which we will make such changes. We then bound the number of places
where we have to subdivide a block. Finally we give the choices of
the paths of $X^\star$ and exhibit the required right continuation.

\subsection{Minimum orders along a sweep}\label{sec:records}

By Lemma~\ref{lem:tight} we have a right continuation
\[
             X=Z_0\subsetneq Z_1\subsetneq\cdots\subsetneq Z_N=Y
\]
consisting of disks. Each increment has order at most $2D+2\le s_0$.
The disk $Y$ is terminal by the partition at the last fork. For
$j=0,\ldots,N$, put $\mu_j=\min_{[X,Z_j]}f$.

Start with $C_0=X$, $h_0=h$. Each time $\mu_j<\mu_{j-1}$, take as
next set $C_i$ the least minimiser of $\ell$ on $[X,Z_j]$. Write
$j_i=j$ and $h_i=f(C_i)$. We call the $C_i$ the \emph{records}.
By Lemma~\ref{lem:disk}, they are nested disks and $h_i=\mu_{j_i}$.
Stop as soon as $h_i\le K-2d$. If this does not happen, denote the
last record by $C_r$. We then use one additional disk $C_*$, as
specified below.

For the ordinary records with $i\ge1$ put $\Delta_i=h_{i-1}-h_i$.
We have
\begin{equation}\label{eq:drops}
                  \Delta_i\ge1,\qquad \sum_i\Delta_i\le2d+s_0 .
\end{equation}
Indeed, only the last decrease can bring the order below $K-2d$.
Removing $Z_{j_i}\setminus Z_{j_i-1}$ from $C_i$ gives a set in
$[X,Z_{j_i-1}]$ of order at most $h_i+s_0$, by~\eqref{eq:posi}.
Hence each decrease is at most $s_0$.

\subsection{The last fork}\label{sec:terminal}

Suppose that $h_r>K-2d$ at the end of the sweep. Let $k'$ be the
number of primal vertices in the bag at the last fork. A path $P$
divides $\co Y$ into two light disks. On $\gamma Y$ mark the two
spokes incident with each end point of $P$. On each of the two arcs
between these end points take $k'-H$ internal primal vertices and mark
both boundary spokes at each of these vertices. There are sufficiently
many such vertices, since the disk bounded by $P$ and the other arc
has order at most $H$. We have marked at most $4+4D$ spokes. These
marks on spokes are unrelated to the marks on sets in
Section~\ref{sec:tests}. See Figure~\ref{fig:terminal}.

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.8cm]
\fill[cool!75] (0,0)--(2.4,1)--(4.4,.53)--(6.6,1)--(9,0)--(6.6,-1)--(2.4,-1)--cycle;
\draw[inkline] (0,0)--(2.4,1)--(6.6,1)--(9,0)--(6.6,-1)--(2.4,-1)--cycle;
\draw[bline] (2.4,1)--(4.4,.53)--(6.6,1);
\draw[common] (0,0) to[out=64,in=116] (9,0);
\foreach \x/\y in {2.15/.9,6.85/.9,3.8/-1,5.2/-1}{
\fill[rust] (\x,\y) circle (2.55pt);}
\node[above, pine] at (4.5,3.23) {$P$};
\node[sea] at (4.6,-.19) {$C_*$};
\pointat{0,0}\pointat{9,0}
\node[align=left,text width=4.7cm,anchor=west,note] at (9.94,.45) {Each of the two new disks\\omits the marked vertices\\on the opposite arc.};
\end{tikzpicture}%
}
\caption{The last fork. The marks keep the ends of $P$ and enough vertices on each arc of the boundary. The same path still partitions the exterior after the unmarked part of the disk moves inward.}\label{fig:terminal}
\end{figure}

\begin{lemma}\label{lem:terminal}
Let $T\subseteq Y$ be a disk with $f(T)\le f(Y)$. If $\gamma T$
contains all the marked spokes, then $T$ is terminal.
\end{lemma}
\begin{proof}
Both end points of $P$ are on $\gamma T$, and the open part of $P$
lies outside $T$. Thus $P$ divides $\co T$ into two disks. The number
of primal vertices on $P$ and $\gamma T$ together is at most $k'$.
By Lemma~\ref{lem:contacts}, the marked spokes occur in the same cyclic
order on $\gamma T$ and $\gamma Y$. Hence each of the two disks omits
at least $k'-H$ of these vertices and has order at most $H$.
\end{proof}

Of all disks in $[X,Y]$ retaining the marked spokes, take one of
minimum half-perimeter, breaking ties by taking an inclusion-minimal
one. Call this disk the \emph{terminal record} $C_*$. Such a disk
exists as $Y$ is a candidate. Every disk in $[C_*,Y]$ retains the
spokes, since the two quadrilaterals at each marked spoke have
prescribed different colours. Thus $C_*$ minimises $f$ and $\ell$ on
$[C_*,Y]$ by Lemma~\ref{lem:disk}. Also
\[
 \ell(C_r\cap C_*)\le\ell(C_r)+\ell(C_*)-\ell(C_r\cup C_*)\le\ell(C_r).
\]
Since $C_r$ is the least minimiser of $\ell$ on $[X,Y]$, we have
$C_r\subseteq C_*$. Equality is possible.

\begin{observation}\label{obs:route}
Between any two consecutive records there is a sweep of cap at most $s_0$.
\end{observation}
\begin{proof}
For the step from $C_{i-1}$ to $C_i$, use, for $0\le j\le j_i$,
the sets
\begin{equation}
 (Z_j\cap C_i)\cup C_{i-1}. \label{eq:route}
\end{equation}
As $C_i$ minimises $f$ on $[C_i,Z_{j_i}]$ and $C_{i-1}$ minimises
$f$ on $[X,C_{i-1}]$, we can apply Lemma~\ref{lem:push} twice.
For the step from $C_r$ to $C_*$ use the same construction with
$C_*$ in place of $C_i$ and $N$ in place of $j_i$.
\end{proof}

\subsection{The intersection of a record and a block}

Consider a number of pairwise disjoint closed subintervals of positive
length of the blocks of $\gamma X$. Each can be made a block by
fixing the remaining spokes. Call these the \emph{tested blocks}.
They are separated by at least one spoke. We can group them on $p$
pairwise disjoint shortest paths of $\gamma X$, which we call host
paths. In particular we may take the original blocks as host paths,
so that $p\le m$.

For a tested block $I$ let $U_I$ be obtained from $X$ by taking the
outermost path in $I$. Let $C$ be a disk containing $X$. We use the
following two properties.
\begin{enumerate}
\item $C$ \emph{covers} $I$ if $U_I\subseteq C$.
\item $C$ \emph{agrees} with $X$ at $I$ if $\gamma C$ contains the
path of $X$ in $I$ and the two spokes of $\gamma X$ immediately before
and after it. We call these two spokes the guard spokes of $I$.
\end{enumerate}
If $C$ agrees with $X$ at $I$, then the two sets agree on the entire
star of each primal vertex of $I$, including any primal end point.
Indeed the two incident boundary spokes are the same and the inside
sectors are nested. The following two lemmas will allow us to bound
the number of blocks where neither property holds.

\begin{lemma}\label{lem:disjoint-crosscuts}
Let $X\subseteq C$ be disks. Let a finite family of simple arcs in $C$ have distinct ends on
$\gamma C$ for each arc, pairwise disjoint open parts in the interior of $C$, and no point in
the open disk of $X$. Suppose each open arc meets $\gamma X$. For each arc take the side it
cuts off away from the open disk of $X$. These sides have disjoint interiors, and their
boundary arcs on $\gamma C$ have disjoint relative interiors.
\end{lemma}
\begin{proof}
The interior of $X$ is connected and lies on one side of each crosscut.
The open region cut off on the other side misses even $\gamma X$, as
each point of $\gamma X$ is a limit of interior points of $X$. Each
other open crosscut is connected, misses the first crosscut, and meets
$\gamma X$. It is therefore on the side containing $X$. Interchanging
the roles of the two crosscuts gives the converse assertion. It follows
that the two open regions are disjoint. A common open subarc of
$\gamma C$ would put points immediately inside $C$ in both regions.
This also proves the assertion when the crosscuts share end points.
\end{proof}

\begin{lemma}\label{lem:cross}
Let $C\supseteq X$ be a disk with $t$ marked spokes on $\gamma C$. Suppose that no disk $C'$
with $X\subseteq C'\subsetneq C$ contains the marked spokes in its boundary and has
$\ell(C')\le\ell(C)$. Then $C$ agrees with $X$ at, or covers, all but $O(p+t)$ tested blocks.
If $t=0$ and all the tested blocks lie on one subarc of one host
path strictly inside $C$, all but at most two are covered.
\end{lemma}
\begin{proof}
Suppose that we have a crosscut of $C$ which is a shortest path in
$Q$ and avoids the interior of $X$. Replace the arc of $\gamma C$ on
the side away from $X$ by this crosscut. The resulting disk is a
proper subdisk of $C$, contains $X$, and has no larger half-perimeter.
Thus the replaced arc must contain a marked spoke. For any collection
of crosscuts as in Lemma~\ref{lem:disjoint-crosscuts} the marked
spokes obtained in this way are distinct.

Split each host path at all its contacts with $\gamma C$, including
contacts at face nodes. Each part with both end points on $\gamma C$
and open part in the interior of $C$ is such a shortest crosscut.
Their open parts are disjoint and lie on $\gamma X$. Thus there are
at most $t$ such parts. Each host path has at most two further parts
in the interior with an end point off $\gamma C$. If the whole path
is in the interior, count it as one such part. Omit from consideration
the tested blocks at the ends of these parts and their immediate
neighbours. This omits $O(p+t)$ blocks. At each remaining tested
block we either have agreement or the block lies in one of $O(p+t)$
runs strictly inside $C$, each on one host path.

In such a run replace the tested blocks by their outermost paths.
The path obtained is still shortest, as the lengths have not changed.
Consider, in order, those replacements which touch $\gamma C$. Pair
the first with the second, the third with the fourth, etc. For each
pair take the path from the last contact of the first replacement
to the first contact of the second. Its open part misses $\gamma C$
and contains an intervening original spoke strictly inside $C$. Thus
it is in the interior of $C$. It misses the open disk of $X$, since
the substitutions give a completion containing $X$. See
Figure~\ref{fig:cross}.

The crosscuts obtained from all pairs have disjoint open parts. Indeed
they belong to the same simple cycle obtained by making the substitutions
simultaneously. Each contains in its open part a point of $\gamma X$.
By Lemma~\ref{lem:disjoint-crosscuts} we have at most $t$ pairs, and
at most one unpaired replacement per run.

All remaining replacements are strictly inside $C$. The lenses between
a replacement and the original path are contained in $C$, unless one
of them contains the whole exterior of $C$. By disjointness this can
happen for at most one block. The lemma follows. In the special case
we can start with the given subarc as a single run. There can be no
pair, so at most one replacement touches $\gamma C$, and at most one
other can have a lens containing the exterior.
\end{proof}

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.8cm]
\begin{scope}
\fill[warm] (0,0)--(2,0)--(2.4,-1)--(4.5,-1)--(5,0)--(7,0)--(0,0);
\draw[aline] (0,0)--(2,0)--(2.4,-1)--(4.5,-1)--(5,0)--(7,0);
\draw[common] (2,0)--(5,0);
\pointat{2,0}\pointat{5,0}
\node[above,pine] at (3.5,0) {new arc};
\node[below,rust] at (3.5,-1) {old arc};
\end{scope}
\begin{scope}[shift={(8.4,0)}]
\fill[cool!60] (0,-1.62) rectangle (6.6,0);
\draw[inkline] (0,0)--(6.6,0) node[right] {$C'$};
\draw[aline] (0,-1.19)--(6.6,-1.19) node[right] {$X$};
\draw[common] (.5,-1.19)--(1.43,0)--(2.42,-1.19)--(4.18,-1.19)--(5.17,0)--(6.1,-1.19);
\pointat{1.43,0}\pointat{5.17,0}
\draw[ink,thin,<->] (1.43,.34)--(5.17,.34) node[midway,above] {replaceable arc};
\end{scope}
\end{tikzpicture}%
}
\caption{Two uses of a crosscut. An arc of the inner boundary can replace an outer arc (left). Two outermost paths touching the boundary give a crosscut through an intervening spoke of the original path (right).}\label{fig:cross}
\end{figure}

\subsection{Choosing the additional fixed spokes}

We now consider all subintervals $I$ of the original blocks, with end
points at arbitrary nodes of $Q$. We require positive length and
include the end points. When testing one such interval fix the original
spokes outside it. By Lemma~\ref{lem:lenses}, the choice of its
outermost path is unchanged if we test several disjoint intervals
simultaneously. In particular $U_I$ is a completion of the original
layout.

Call $I$ \emph{bad} if at least one of the following conditions holds.
\begin{enumerate}
\item A marked spoke of Section~\ref{sec:terminal} lies on the path of $X$ in $I$ or is one
of its two guard spokes.
\item Some record before the first record that covers $I$ does not agree with $X$ at $I$. If
no record covers $I$, some record does not agree. Here the records include $C_0$ and, if it
is used, $C_*$.
\item The first record covering $I$ is an ordinary record $C_i$ with $i\ge1$, and with
$A=Z_{j_i-1}$, $A'=Z_{j_i}$ and $g_i=K-h_{i-1}$,
\begin{equation}
 \min_{[X,A\cup U_I]}f<h_{i-1}\qquad\text{or}\qquad|\partial(A\cap U_I)\setminus\partial U_I|>g_i . \label{eq:bad}
\end{equation}
\end{enumerate}
The first condition applies only if we have a terminal record. The
purpose of the two inequalities in the third condition is to allow
us to use the table of Section~\ref{sec:table} up to and including
the step at which the minimum order decreases.

\begin{lemma}\label{lem:exceptions}
Every collection of pairwise disjoint bad intervals has $O(m+D+s_0+d)$ members. Consequently
one can fix $O(m+D+s_0+d)$ further spokes of $X$ so that no block of the refined layout, and
no subinterval of one, is bad.
\end{lemma}
\begin{proof}
Take a collection of disjoint bad intervals. We can use all of these
as tested blocks simultaneously, with at most $m$ host paths. We count
separately the intervals satisfying each of the three conditions.
The first condition accounts for $O(D)$ intervals, as there are at
most $4+4D$ marked spokes and any spoke is a guard spoke for at most
two of the intervals.

\emph{The second condition.}
First consider only the ordinary drops $C_{i-1}\subseteq C_i$, excluding the terminal record.
With at least two contacts, pair the old and new arcs by Lemma~\ref{lem:contacts}. Each
disappearing old arc is strictly longer than its new partner. Otherwise replacing the new arc
by the old one removes exactly the corresponding region of the difference and gives a proper
subdisk of $C_i$ containing $C_{i-1}$, hence in $[X,Z_{j_i}]$, of no greater half-perimeter. This
contradicts the choice of the least minimiser. The spoke counts of the two arcs have the same
parity by bipartiteness, even for endpoints at face nodes. Thus each replacement accounts for
at least one unit of $\Delta_i$, and their number is at most $\Delta_i$. With at most one
contact count a single change, also paid for by $\Delta_i\ge1$.

List as separate cyclic positions of $\gamma X$ every primal vertex, every face node and
every open spoke. After each ordinary record retain exactly the positions on its boundary.
Lost positions are strictly inside the new disk and cannot return. By
Lemma~\ref{lem:contacts} applied to $X$ and the preceding record, the surviving positions
occur in their original cyclic order on that record. For shared spokes this also follows by
subdividing each at its midpoint. With fewer than two contacts the order assertion is
trivial. Each disappearing open arc therefore deletes a consecutive interval of the surviving
list, possibly empty. In the case of at most one contact between records the deletion is
again consecutive, leaving at most one position.

Colour the original positions by their first deletion record, giving a final common colour to
survivors. For each adjacent pair in the original cyclic list with different colours, charge
the transition to the first deletion separating the pair. Just before that deletion the two
positions are still adjacent. Only the two ends of a deleted interval can separate such a
pair, even if earlier deletions left gaps in the original list. If both positions vanish at
the same record their colours are equal, so no transition is charged for that pair. Thus
there are at most $1+2\sum_i\Delta_i$ constant-colour runs.

Cut the runs at the ends of the original blocks. Set aside any tested interval meeting a cut
or a run end, counting its two guard spokes as part of the interval. Disjointness bounds this
cost by $O(m+\sum_i\Delta_i)$. On a surviving run every ordinary record agrees with $X$ at
the remaining tested blocks, since both guards survive too. Consider instead a run first
deleted at $C_i$. Every earlier record agrees there. The subarc from the first remaining
tested block to the last, including all intervening face nodes and spokes, lies strictly
inside $C_i$. It lies in one original block because we cut at the block ends.
The last assertion of Lemma~\ref{lem:cross} with $t=0$ shows that all but at most two of these tested blocks are covered by
$C_i$. For a block covered by then, agreement holds at every record preceding its first
coverage. Thus the second condition costs at most two additional exceptions per deleted run.
For the terminal record, if present, apply Lemma~\ref{lem:cross} with
at most $4+4D$ marked spokes and $p\le m$. By~\eqref{eq:drops} the
total number of intervals counted for the second condition is
$O(m+D+s_0+d)$.

\emph{The third condition.}
Let $\mathcal I$ be the set of intervals of the collection first covered by $C_i$, $i\ge1$.
For these, $X\subseteq U_I\subseteq C_i\subseteq A'$. For each $I\in\mathcal I$ that
satisfies the first inequality of~\eqref{eq:bad} choose a minimiser $V_I$ of $f$ on $[X,A\cup
U_I]$. The sets $V_I\setminus A$ lie in the lenses of distinct blocks and are disjoint. So
the intersection of one $V_I$ with the union of others lies in $[X,A]$ and has order at least
$h_{i-1}$. By submodularity the union of $j$ of these sets has order at most $h_{i-1}-j$. It
lies in $[X,A']$, so $j\le\Delta_i$.

For the second inequality, a vertex of $\partial(A\cap U_I)\setminus\partial U_I$ is mixed
for $A$ and has its whole star in $U_I$, hence in $A'$. It is incident with an edge of
$U_I\setminus X$, since $X\subseteq A$. These vertices are distinct for different $I$,
because the lenses have disjoint stars. Therefore
\[
 \sum_{I\in\mathcal I}|\partial(A\cap U_I)\setminus\partial U_I|\le|\partial A\setminus\partial A'|\le K-f(A')\le g_i+\Delta_i ,
\]
and if $j$ intervals exceed $g_i$, integrality gives $j(g_i+1)\le
g_i+\Delta_i\le\Delta_i(g_i+1)$, since $\Delta_i\ge1$. Thus $j\le\Delta_i$. Summing over $i$
gives the bound.

\emph{Choosing the spokes.}
On each original block take a bad interval whose last node comes
first in the order along the block. Select this node and discard all
intervals containing it. Repeat until there is no bad interval left.
The intervals used to select nodes are pairwise disjoint, and hence
we select $O(m+D+s_0+d)$ nodes. Fix both spokes at each of these
nodes. No remaining block can contain a bad interval. Note that this
is an existence proof. In the algorithm we try all possibilities for
the additional spokes.
\end{proof}

\subsection{Construction of the right continuation}

We first give an elementary observation in the form in which we will
use it. It allows us to apply a step computed for $X$ at a different
set $R$.
\begin{lemma}\label{lem:replay}
Let $X,R$ be sets and let $S$ be a set of primal vertices such that $X$ and $R$ agree on the
entire star of each vertex in $S$. Suppose $V\subseteq W\subseteq X$ and every edge of
$X\setminus V$ has both ends in $S$. For $A\in\{V,W\}$ put $\widetilde
A=R\setminus(X\setminus A)$. Then $\widetilde V\subseteq\widetilde W$ and
\[
 \widetilde W\setminus\widetilde V=W\setminus V,\qquad
 w(\widetilde V,\widetilde W)-f(R)=w(V,W)-f(X).
\]
\end{lemma}
\begin{proof}
Every edge of $X\setminus V$ belongs to $R$ by agreement, giving the inclusion and the
increment identity. On the stars in $S$ the replayed pair is identical to the original pair.
At every vertex outside $S$ both original sets agree with $X$ and both replayed sets agree
with $R$. Hence
\[
\begin{aligned}
 w(\widetilde V,\widetilde W)-w(V,W)
 &=|\partial R\setminus S|-|\partial X\setminus S|\\
 &=f(R)-f(X),
\end{aligned}
\]
where the second equality uses $\partial R\cap S=\partial X\cap S$.
\end{proof}

\begin{figure}[htbp]
\centering
\scalebox{0.94}{%
\begin{tikzpicture}[x=1cm,y=.73cm]
\draw[inkline] (0,0)--(14,0);
\draw[common] (0,0)--(1.2,0)--(2.2,1.08)--(6,1.08)--(7,0)--(14,0);
\foreach \x in {2.4,8.85}{
\draw[aline,dashed] (\x,0) to[out=-37,in=-143] (\x+3.45,0);
\radnode{\x}{0}\fill[ink] (\x+3.45,0) circle (1.7pt);}
\draw[->,rust,thick] (4.12,-.66)--(4.12,-.08);
\node[above, pine] at (4.12,1.08) {next record};
\node[below] at (4.12,-.94) {restore now};
\node[below] at (10.56,-.94) {keep the substitution};
\node[right,ink] at (14,0) {$X$};
\end{tikzpicture}%
}
\caption{Restoring one block. The current record agrees with the original disk along the pending path and both adjacent spokes. The local change has the same cost relative to the order of either disk.}\label{fig:replay}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{lem:rep}]
It remains to consider $h>K-2d$ and to construct a right continuation.
Take the refinement of Lemma~\ref{lem:exceptions}. For each block $I$
we make the following choice. Here $C_i$ is an ordinary record and
$C_*$ is the terminal record, if present.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
First record covering $I$ & Path chosen for $X^\star$\\
\midrule
$C_0=X$ & $M_I(K-h)$\\
$C_i$, $i\ge1$ & $M_I(K-h_{i-1})$\\
$C_*$ & $M_I(K-h_r)$\\
No such record & Innermost path of $I$\\
\bottomrule
\end{tabular}
\end{center}
All indices are between 0 and $2d$, since we use the order of a
record preceding the stopping condition.

\emph{Correctness of the choices.}
If $C_0$ covers $I$, then $U_I=X$, so the original path is outermost
and is eligible. Suppose $C_i$, $i\ge1$, is the first record covering
$I$. Put $A=Z_{j_i-1}$, $A'=Z_{j_i}$, $g_i=K-h_{i-1}$. Intersect
the sets $Z_0,\ldots,Z_{j_i}$ with $U_I$. This gives a sequence
from $X$ to $U_I$. For a step $V\subsetneq W$ preceding the last
step we have $W\cup U_I\in[X,A\cup U_I]$. As $I$ is not bad, the
first inequality of~\eqref{eq:bad} does not hold. By~\eqref{eq:down},
\[
          w(V\cap U_I,W\cap U_I)\le K+h-h_{i-1}=h+g_i.
\]
The last step is from $A\cap U_I$ to $U_I$ and has joint order at
most $h+g_i$ by the failure of the second inequality of~\eqref{eq:bad}.
Thus the path in $X$ is eligible at $g_i$.

If the first record covering $I$ is $C_*$, intersect the whole sweep
with $U_I$. For each step we have $W\cup U_I\in[X,Y]$. The minimum
order on this interval is $h_r$, giving the bound $K+h-h_r$ by
\eqref{eq:down}. Thus the original path is eligible at $K-h_r$.

By Lemma~\ref{lem:table} the chosen paths give a completion contained
in $X$. For each block covered by some record we have an $(h+g)$-sweep
from its chosen path to the path of $X$, where $g$ is the index used
in the table.

\emph{The invariant.}
Starting at $X^\star$, restore the original paths of $X$ in the blocks
covered by $C_0$, one at a time. The table gives joint order at most
$h+(K-h)=K$ and cap at most $s_0$. Other choices affect disjoint
stars. We maintain the following property after processing a record
$C$. The current set is obtained from $C$ by deleting, in the blocks
not yet covered by $C$, the edges of $X\setminus X^\star$ belonging
to these blocks. The property now holds for $C_0$.

\emph{The induction step.}
For each subsequent record $C_i$, write $C_{i-1}$ for its predecessor, taking $C_r$ as
predecessor when the new record is $C_*$. At the beginning of the stage ending at $C_i$,
restore the path of $X$ in the blocks first covered by $C_i$, one at a time, by replaying the
auxiliary sequences from the tables. The record $C_{i-1}$ agrees with $X$ at these blocks.
The local sequence for a block stays between its path in $X^\star$ and its path in $X$, so it
changes only edges inside $X$, in the lens below the path of $X$. On the stars that meet this
lens, $C_{i-1}$ and $X$ contain the same edges. Inside the lens all edges are in $X$, and
along the path of $X$ the agreement, with the guard spokes, fixes the side of every edge. By
locality take the other reference paths in the table to be those of $X$. Write $R$ for the
current set with this block restored, leaving all other pending blocks in place. Replay a
local state $V$ as $\widetilde V=R\setminus(X\setminus V)$.

Figure~\ref{fig:replay} illustrates the substitution.
Let $S$ consist of the vertices incident with edges removed from $X$ by the choice of
$X^\star$ in this block. By the preceding agreement and the disjointness of the stars for
different blocks, $R$ and $X$ agree on all stars in $S$. Moreover $f(R)=h_{i-1}$. Indeed,
each other pending substitution changes the same stars as it would in $X$, where it exchanges
two completions of order $h$. These changes have disjoint sets of incident vertices, so their
total effect on the order of $C_{i-1}$ is zero. For every table step $V\subsetneq W$ up to
the restoration of $X$, all edges of $X\setminus V$ have both ends in $S$.
Lemma~\ref{lem:replay} now gives
\[
 w(\widetilde V,\widetilde W)=h_{i-1}+w(V,W)-h
 \le h_{i-1}+g=K,\qquad
 \widetilde W\setminus\widetilde V=W\setminus V .
\]
In particular the bound on joint order is $K$ even if the corresponding
step in the table has joint order larger than $K$. The increment has
order at most $6d+2\le s_0$.

Next follow the sweep of Observation~\ref{obs:route}. Subtract from every set of~\eqref{eq:route} the differences between $X$
and $X^\star$ in the blocks that are not yet restored. All these sets lie between $X$ and
$C_i$, and both agree with $X$ at the blocks that $C_i$ does not cover, since these blocks
are not bad. So on the stars incident with the inward lenses of a pending block every set of
the stage has the same edges as $X$, and the subtraction exchanges the same boundary vertices
for the same number of others in all of them. Joint orders and increments do not change. At
the end of the route the invariant holds for $C_i$, including when the route has no
strict step.

\emph{Termination.}
At a stop with $h_i\le K-2d$, restore the remaining blocks by direct steps. Agreement gives
joint orders at most $h_i+d\le K$ and the differences have order at most $d\le s_0$. We can
then continue with the union of the sweep of $X$ with the record, which is a continuation by
Lemma~\ref{lem:push}. At the terminal record leave the remaining substitutions in place. The
substituted arcs are inward and meet the unchanged boundary only at their ends or along the
corresponding old arcs. Indeed the new portions off $\gamma X$ lie in the open disk of $X$,
and agreement with the guard spokes fixes the incidences on the old arcs. Separation keeps
substitutions disjoint. Thus the resulting boundary is simple, the disk lies in $C_*\subseteq
Y$ and its half-perimeter equals that of $C_*$. The only deleted spokes lie on the replaced paths of
$X$, which contain no mark by the first condition. It is terminal by
Lemma~\ref{lem:terminal}. This gives a right continuation of $X^\star$ of cap at most $s_0$.
This proves the lemma, as we have already obtained the left continuation.
\end{proof}

\section{The exact algorithm}\label{sec:system}

We now have all the ingredients for the algorithm. We first give the
algorithm for a triconnected plane graph and $2\le K\le n$. For the
choice of the parameters see~\eqref{eq:params}. If $d<10^6$ we use
the first algorithm of Section~\ref{sec:equations}. Otherwise take
$N=10^{50}d$.

\subsection{The algorithm for the decision problem}

Form the list $\cM$ as follows, omitting sets of order larger than
$K$ and including for each set also its complement.
\begin{enumerate}
\item List all sets of order at most $s$, using Lemma~\ref{lem:small}.
\item For each sequence of at most $N$ pairs of nodes of $Q$ at
distance at most $d$, take the fixed shortest path for each pair.
If each node has even degree in the resulting collection of paths,
add both fillings, using Lemma~\ref{lem:fill}.
\item For each separated layout with at most $N$ entries, add the
sets obtained by the procedure of Section~\ref{sec:lift}.
\end{enumerate}
Execute steps 1--4 of Section~\ref{sec:tests} with this list.
Use Gaussian elimination over $\FF_2$ to determine whether the system
has a solution. If there is a solution, answer that $\tw(G)\ge K$.
Otherwise answer that $\tw(G)<K$.

Note that the algorithm does not have to decide whether a cycle
is rich or sparse. Also, the tree of disks, the records, and the
choices made in the proof of Lemma~\ref{lem:rep} are used only in
the proof of correctness.

\subsection{The size of the descriptions}\label{sec:bounds}

For completeness we verify that a single bound $N$ on the number of
entries suffices. We only have to consider the layouts used at an edge
of the tree and its incident forks. In particular we need not close
the list under taking arbitrary symmetric differences.

\begin{lemma}\label{lem:budget}
Let a tree as in Lemma~\ref{lem:tree} exist at bag size $K$.
For each sparse tight cycle take the layout of Theorem~\ref{lem:layout}.
The descriptions needed to compare these layouts, to adapt them at a
fork and to apply Lemma~\ref{lem:shortfork} occur in $\cM$. The canonical
fillings of the layouts and their intermediate refinements are marked.
\end{lemma}
\begin{proof}
\emph{The initial layouts.}
There are fewer than $10^6$ selected long shortcuts and at most
$2\cdot10^6$ deleted intervals, of at most $b+1$ nodes each.
Using $\lfloor d/100\rfloor\ge d/200$, $b\ge d^{3/2}/2$
and $K<4096(d+1)^2$ gives fewer than $10^{12}\sqrt d$ portions.
The selected short deletions use at most $4\tau$ nodes. At scale
$l$ at most $2\tau/l$ such intervals are removed. Splitting into
sources as in Lemma~\ref{lem:proximity} therefore gives fewer than
$10^{14}(\sqrt d+d/l)$ sources.

There are at most six ordered adjacencies per source on average, and
at most $10^6$ starts per covering subpath at the specified scale. Sum over
powers of two, using $\log_2(2d)\le\sqrt d$ and $\sum_l1/l\le2$.
Including pieces at the cap and shortened last pieces gives fewer than
$10^{23}d$ pieces. For guards meeting a point, take the largest
intended size $m$. All their starts lie within $11m$ of the point
along the portion, and their sizes are at least $m/2$ apart from
truncation of the final piece. Thus $10^4$ colours suffice.
Lemma~\ref{lem:excess} gives $\sum_J\delta(J)\le3\cdot10^4\tau$.
Fixing the spokes at repeated levels costs at most four times this sum.
Enlarging the short selected deletions as in Theorem~\ref{lem:layout}
costs at most $20\tau$ more spokes. Thus $10^{30}d$ entries suffice
for each initial layout.

\emph{Refinements.}
At one fork the union of two such sets of fixed spokes, with the fork
ends and at most $4(D+d)$ deletion ends also fixed by incident spokes,
uses fewer than $10^{32}d$ entries, counting the intervening blocks.
The same bound holds at every intermediate refinement.
For a layout with $m$ entries the proof of Lemma~\ref{lem:exceptions}
uses fewer than $10^{10}(m+D+s_0+d)$ additional fixed spokes.
Indeed there are at most $1+2(2d+s_0)+2m$ runs after cutting.
At most a constant number of disjoint intervals meet each end even
with the two adjacent spokes included, and at most two further
intervals per run fail the coverage test. For $t'\le 4+4D$ terminal
marks the crosscut proof splits at most $m$ paths at the ends of at
most $t'+2m$ interior stretches. It sets aside at most two neighbouring
intervals on each side per end, charges at most $2t'$ paired contacts
and one unpaired contact per run, and allows one exterior lens.
The two tests of~\eqref{eq:bad} cost at most $2(2d+s_0)$ together.
Fixing both spokes at each chosen node gives the asserted bound.

The refinement of Lemma~\ref{lem:rep} and the intermediate descriptions
of Corollary~\ref{lem:lift} thus use fewer than $10^{45}d$ entries,
even counting two new entries per additional fixed spoke.
Applying that corollary separately to each required layout proves the
marking assertion.

\emph{Shortcuts.}
In a comparison of packets we use at most two packets.
They have at most $2(D+d)$ shortcuts and at most $4(D+d)$ deleted
intervals. Cutting the original paths at these ends and subdividing
the remaining runs and deletions at spacing $d$ takes fewer than
$10^6d$ pieces, using $2K/d$ for an original cycle.
Strong insertions use at most $(D+d)/4$ single spokes per packet,
and each weak insertion uses one fixed path. Where a layout is
involved, use its existing division, fixing the deletion ends as above.
The canonical changes in Lemma~\ref{lem:transfer} use sublists of this
division together with the insertions. The same bounds apply to their
partial sums. Common subdivisions in Lemma~\ref{lem:div} use the union
of two checkpoint sets, and a fork uses three cycles. Even allowing
one hundred copies of the largest of these descriptions stays below
$N$. Corrections of order at most $s$ are listed directly. All required
uses of the list are therefore covered.
\end{proof}

\subsection{Correctness and time analysis}

\begin{lemma}\label{lem:complete}
If $\tw(G)<K$, the system constructed by the algorithm has no solution.
\end{lemma}
\begin{proof}
For the full system this follows from Lemma~\ref{lem:full}. Suppose
we use the smaller system and have a solution. Take a tree as in
Lemma~\ref{lem:tree} with $h=K$. We associate a value $\lambda(F)$
with each boundary $F$ of a true disk. We use the same value at both
ends of the corresponding edge of the tree.
\begin{enumerate}
\item If $F$ is light, take $\lambda(F)=\Phi(F)$.
\item If $F$ is tight and rich, take $\lambda(F)=\Psi(F)$.
\item If $F$ is tight and sparse, take $\lambda(F)=\Phi_\pi(F)$, where
$\pi$ is the division given by a layout of Theorem~\ref{lem:layout}.
\end{enumerate}
In the first case we can change the division by Lemma~\ref{lem:div},
and in the second case we can change the packet by Lemma~\ref{lem:packet}.
In the third case we can make the required refinements by
Lemmas~\ref{lem:compare} and~\ref{lem:budget}. It now follows from
Lemma~\ref{lem:shortfork} that the three values at each fork sum to zero.

To the incidence belonging to the disk $X$ assign the value
\[
               \lambda(\gamma X)+\mathbf 1_{\{e_0\in X\}} .
\]
At a fork exactly one of the three sets contains $e_0$, so that
the three values sum to one. At the ends of an internal edge the
two sets are complementary, so again the two values sum to one.
For a leaf corresponding to $e$ use the four single spokes of its
quadrilateral. All corrections are zero, so by~\eqref{eq:normal}
we obtain $y_{\{e\}}=0$. This contradicts Lemma~\ref{lem:full}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
For $K=1$ it suffices to test whether $E=\varnothing$, and for
$K\ge n$ a single bag suffices. Use Lemma~\ref{lem:tricon}, dealing
directly with the graphs on at most three vertices. The correctness
of the first algorithm follows from Lemmas~\ref{lem:bramble}
and~\ref{lem:full}, and that of the second from Corollary~\ref{lem:sound}
and Lemma~\ref{lem:complete}.

When $d<10^6$, $K$ is bounded by an absolute constant. Thus the
$n^{O(K)}$ bound for this case is also $n^{O(\sqrt K)}$. In the other
case the list is constructed in $n^{O(d)}$ time. Indeed, the first
part takes $n^{O(s)}$ time, and in the two other parts we try at most
$n^{O(N)}$ descriptions, since $Q$ has $O(n)$ nodes. The work per
description, including the computation of the tables and the enumeration
of the combinations in Section~\ref{sec:lift}, is $n^{O(d)}$.

For each set on the list we use $n^{O(s+D)}$ time to find the
continuations, by Lemma~\ref{lem:search}. By Lemma~\ref{lem:mincut}
each test in step 3 takes polynomial time. Each successful test adds
a mark, so the total work for this step is polynomial in $n$ and
$|\cM|$. The same holds for making the equations and for Gaussian
elimination. Thus the total time for the decision problem is
$n^{O(\sqrt K)}$.

To compute the treewidth, try $K=1,2,\ldots$ until we obtain the
answer yes. The first such $K$ is $t+1$. If $t=0$ we take a tree
with one singleton bag for each vertex, or one empty bag if $V$ is
empty. Otherwise use Lemma~\ref{lem:construct} with $k=t$. We make
$O(n^2)$ further calls to the decision algorithm, each on $O(nt)$
vertices with $K=t+1$. Hence the time for finding the tree
decomposition, including the computation of $t$, is
\[
      n^{O(1)}(n^2)^{O(\sqrt{t+1})}=n^{O(\sqrt t)} .
\]
As $t=O(\sqrt n)$ for planar graphs, the last assertion of the theorem follows.
\end{proof}

\section{Conclusion}

We have given a polynomial-time approximation scheme and an exact
algorithm for the treewidth of planar graphs. The PTAS has been significantly simplifed compared to the previous version.

Whether treewidth on planar graphs is NP-hard remains open. If it is NP-hard, it would be an interesting question whether the current $n^{O(\sqrt t)}$ algorithm is (close to) optimal: its exponent is a square root improvement compared to the $n^{O(t)}$-time algorithm for general graphs of Arnborg, Corneil and Proskurowski~\cite{acp}, so it seems like a ``natural'' algorithm in some sense. Such square root improvements are common for problems on planar graphs; see Marx~\cite{marxsqrt}.

\end{document}